\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry I: Fourier analysis and translations},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\I: Fourier analysis and translations}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We study Fourier analysis on finite Moufang loops $L$ by taking characters of a central subgroup of $L$. For code loops and their vector-valued analogues we recover the loop from the pointed action of its left multiplication group and inversion. We classify projective translations, recover graphs from spans of left multiplications and separate the multiplication channels on octonion products.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{1pt}
\setlength{\abovedisplayskip}{10.5pt plus 3pt minus 5pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Each row of a multiplication table is a left translation $L_x(y)=xy$. For a group, composing $2$ rows gives another row, since $L_xL_y=L_{xy}$.

A loop has a unit, and each row and column of its table is a permutation. The loop is Moufang \cite{Moufang} if
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$. Here $L_xL_y$ need not be a row. How much of the table can we recover from the group generated by its rows?

Let $Q$ be a finite group and $Z$ a finite abelian group, written additively. On $Z\times Q$ we put
$$(s,u)(t,v)=(s+t+c(u,v),uv),\qquad c(1,v)=c(u,1)=0$$
where $c:Q\times Q\to Z$ is the normalized table we seek. We call $v$ the grade of $(t,v)$.

Let $G(c)$ be the group generated by the rows. We keep its action pointed at $(0,1)$ and mark the translations by $Z$ as a subgroup. We forget which permutations were rows. Write
$$[u,f](t,v)=(t+f(v),uv),\qquad K=K(c)=\{f:Q\to Z\mid [1,f]\in G(c)\}$$
so the vertical subgroup $K$ records the shifts in $G(c)$ that fix every grade. The row of $(0,u)$ is $[u,c_u]$, where $c_u(v)=c(u,v)$. For $k\in K$ we have $[u,c_u][1,k]=[u,c_u+k]$.

\begin{samepage}
\begin{theoremA}
The group $G(c)$ determines each row $c_u$ modulo $K$. More precisely, we have
$$G(c)=\{[u,c_u+k]:u\in Q,\ k\in K\}$$
and $2$ such actions are conjugate by a bijection preserving the markings if and only if, after identifying $Q$ and $Z$ by group isomorphisms, we have
$$K(c')=K,\qquad c'_u+K=c_u+T_u h-h+K\quad(u\in Q)$$
for some $h:Q\to Z$ with $h(1)=0$. Here $T_u h(v)=h(uv)$ and the conjugacy adds $h(v)$ in grade $v$. In fixed coordinates the number of normalized tables giving this group is
$$\#\{c':G(c')=G(c)\}=\sum_{J\le K}\mu(J,K)b(J)$$
where $\mu$ is the M\"obius function of the lattice of shift-invariant subgroups of $K$ containing the constants. Here $b(J)$ counts the normalized tables $c'$ with $c'_u\in c_u+K$ for all $u$ and $K(c')\subseteq J$. The formula also holds when both sides count only Moufang tables.
\end{theoremA}
\end{samepage}

We also count these tables up to isomorphism. The Moufang identity already holds in $Q$, so it amounts to the linear equations
$$c(u,v)+c(w,u)+c(uv,wu)=c(v,w)+c(u,vw)+c(uvw,u)$$
for $u,v,w\in Q$, obtained by comparing the central coordinates.

Can different Moufang loops give the same group? Take the signed octonion units~\cite{Baez}
$$O_{16}=\{\pm1,\pm i,\pm j,\pm k,\pm\ell,\pm i\ell,\pm j\ell,\pm k\ell\}$$
where $i,j,k$ are the quaternion units and $\ell$ is the doubling unit. The $8$ pairs $\{x,-x\}$ form the group of grades $V=\mathbb F_2^3$. For $x,y,z$ of grades $a,b,c$ we have
$$(xy)z=(-1)^{\det[a\ b\ c]}x(yz),\qquad (ij)\ell=k\ell,\qquad i(j\ell)=-k\ell$$
so a change of brackets can reverse the sign. Dr\'apal and Vojt\v echovsk\'y \cite{Dra} studied changes of multiplication preserving the associator. Here the product
$$x\circ y=(-1)^{a_1b_1}xy$$
gives a Moufang loop with the same associator and the same left multiplication group. Yet the number of involutions goes from $1$ to $9$. Indeed, writing $x^2=(-1)^{P(a)}$, we have
$$P(a)=1+(1+a_1)(1+a_2)(1+a_3),\qquad x\circ x=(-1)^{P(a)+a_1}$$
so the $8$ units with $a_1=1$ now square to $1$. The third polar of $P$ is the determinant and is unchanged by adding $a_1$. Inversion distinguishes the $2$ tables at once.

We now allow $V$ to have arbitrary dimension. A polynomial map $P:V\to Z$ of degree at most $3$ between finite binary vector spaces, with $P(0)=0$, gives a Moufang loop with square map $P$. For a single central sign this is the code loop construction of Griess \cite{Griess}, in its cubic form as studied by Hsu \cite{Hsu}. For several signs we apply the construction coordinate by coordinate. The second and third polars give the commutators and associators. Write $L_P$ for the resulting loop. For its multiplication we may choose the rows $q_a=c(a,-)$ linear in their argument, with
$$q_a(a)=P(a),\qquad q_{a+b}=q_a+q_b+A(a,b,-)$$
where $A$ is the third polar. Inversion acts by $(s,a)^{-1}=(s+P(a),a)$. Can we still read off $P$ if we have forgotten which points lie above a common grade?

\begin{samepage}
\begin{theoremB}
For a binary cubic $P:V\to Z$ the vertical subgroup is
$$K=Z\oplus M,\qquad M=\operatorname{span}\{A(a,b,-):a,b\in V\}$$
where $Z$ denotes the constant functions. After linear identifications of $V$ and $Z$, conjugacy of the pointed actions with marked central translations is equivalent to
$$M'=M,\qquad q'_a-q_a+B(a,-)\in M\quad(a\in V)$$
for some alternating bilinear map $B:V\times V\to Z$. If $\iota_P$ denotes inversion and $G_P$ the left multiplication group, then
$$(L_P,1,G_P,\iota_P)\simeq(L_{P'},1,G_{P'},\iota_{P'})\quad\Longleftrightarrow\quad L_P\simeq L_{P'}$$
where the left side means conjugacy by a pointed bijection, with no central subgroup marked. The right side means isomorphism of loops.
\end{theoremB}
\end{samepage}

The key to forgetting the marking is the equality
$$\langle g^2:g\in G_P\rangle=\{(s,a)\to(s+w,a):w\in\langle P(V)\rangle\}$$
which recovers a central subgroup directly from the permutations. The prime $2$ matters. We give $2$ Moufang loops of order $81$ and exponent $3$ with the same pointed action and inversion. One complex loop algebra is commutative and the other is noncommutative.

Let us count the possibilities for a single central sign, keeping the octonion rule for changing brackets but allowing extra coordinates. Thus the third polar is the determinant on a quotient of dimension $3$. Its radical $S$ is the kernel of the quotient map. Adding to $P$ the indicator of the complement of $S$ cancels the cubic part. We are left with a quadratic form and a distinguished subspace.

\begin{samepage}
\begin{theoremC}
Over any finite field of characteristic $2$, let $N(r,c)$ count quadratic spaces with a marked subspace of dimension $r$ and codimension $c$, up to isometry of pairs. Then
$$\sum_{r,c\ge0}N(r,c)x^r y^c=\frac{(1+x+x^2)(1+y+y^2)+xy}{(1-x^2)(1-y^2)(1-xy)(1-x)(1-y)}$$
independently of the field. Over $\mathbb F_2$ the number of orbits of cubics with the prescribed third polar is
$$
N(n-3,3)=
\begin{cases}
5&n=3\\
16&n=4\\
33&n=5\\
20n-68&n\ge6
\end{cases}
$$
where $n=\dim V$ and the group acting is the stabilizer of the third polar.
\end{theoremC}
\end{samepage}

What do the individual translations tell us? On $O_{16}$ the central sign gives the splitting
$$f_+(x)=\frac{f(x)+f(-x)}2,\qquad f_-(x)=\frac{f(x)-f(-x)}2$$
into even and odd functions. On the odd part the translations by $x$ and $-x$ differ by a sign.

Each grade thus gives a line of operators. What do these lines determine up to unitary conjugacy?

For a finite group $G$ of grades and an orthonormal basis $(e_b)_{b\in G}$ put
$$L^\alpha_a e_b=e_a e_b=\alpha(a,b)e_{ab}$$
where $\alpha$ takes values on the unit circle $\mathbb T$ and equals $1$ on the unit row and column. We impose no cocycle condition.

\begin{samepage}
\begin{theoremD}
Let $\alpha,\beta:G\times G\to\mathbb T$ be normalized phases and fix $\lambda:G\to\mathbb T$ with $\lambda(1)=1$. A unitary $U$ satisfying
$$U L^\alpha_a U^*=\lambda(a)L^\beta_a\qquad(a\in G)$$
exists if and only if there is a $k\in G$ such that
$$\alpha(a,b)=\frac{\lambda(a)\lambda(b)}{\lambda(ab)}\,\frac{\beta(a,bk)\beta(b,k)}{\beta(ab,k)}$$
for all $a,b\in G$. In this case one can take $Ue_b=\lambda(b)\beta(b,k)e_{bk}$, a monomial unitary acting on labels by right translation.
\end{theoremD}
\end{samepage}

For the $2$ products on $O_{16}$ we can take $k=0$ in additive notation. Indeed
$$\lambda(a)=\mathrm i^{a_1},\qquad \frac{\lambda(a)\lambda(b)}{\lambda(a+b)}=(-1)^{a_1b_1}$$
where $\mathrm i^2=-1$ and the bits are taken in $\{0,1\}$. Multiplying the vector of grade $a$ by $\lambda(a)$ absorbs the extra sign on the odd part.

For a binary cubic with a single central sign we have
$$L^P_a L^P_b=(-1)^{C_P(a,b)}L^P_b L^P_a$$
on the odd sector, where $L^P_a$ is left multiplication by the basis vector of grade $a$. The exponent need not be bilinear. Join $a,b$ when $C_P(a,b)=1$. Morier-Genoud and Ovsienko \cite{MO} proved that this graph, with its binary labels, determines the complex graded algebra. We give the operator version. Write $L^P\sim L^{P'}$ if one unitary conjugates the left operators of each grade up to individual phases, with all labels fixed.

\begin{samepage}
\begin{theoremE}
For normalized cubics $P,P':V\to\mathbb F_2$ we have
$$L^P\sim L^{P'}\quad\Longleftrightarrow\quad C_P=C_{P'}\quad\Longleftrightarrow\quad P'\in P+V^*$$
where $C_P(a,b)=P(a+b)+P(a)+P(b)$. Among these $2^{\dim V}$ possibilities the squares
$$(L^P_{e_j})^2=(-1)^{P(e_j)}I,\qquad 1\le j\le\dim V$$
select a unique cubic when $e_1,\ldots,e_{\dim V}$ form a basis of $V$.
\end{theoremE}
\end{samepage}

What if we forget the addition of the labels? Pick a unitary $U_j$ on each line, indexed by $j\in J$. A matching must preserve the data
$$U_iU_j=(-1)^{B_{ij}}U_jU_i,\qquad D=\left\{t\in\mathbb F_2^J:\prod_{j\in J}U_j^{t_j}\in\mathbb C I\right\}$$
where any fixed order will do. These conditions suffice. If the third polar has zero radical, the graph alone suffices since $D=\ker B$. In general the graph can even confuse an associative product with a nonassociative one. The smallest example has $64$ vertices.

Let us now forget the lines themselves, keeping just their linear span $\mathcal V$ in $M_N(\mathbb C)$, with $N=\#V$. Multiply $2$ matrices and project the answer orthogonally back onto $\mathcal V$, using the normalized trace. What can this operation tell us about the associator?

\begin{samepage}
\begin{theoremF}
For the left span of a binary cubic with third polar $A$, put $M(X\otimes Y)=\operatorname{pr}_{\mathcal V}(XY)$. We have
$$MM^*L_x=N2^{-\operatorname{rank} A(x,-,-)}L_x$$
so the span determines the distribution of the ranks without any labels.
\end{theoremF}
\end{samepage}

\begin{samepage}
Take $d$ copies of the octonions, each graded by $\mathbb F_2^3$, and a graph $G$ on the factors. For each edge $ij$ with $i<j$, insert a minus sign when the first bits of $x_i$ and $y_j$ are both $1$. On tensor basis vectors this gives
$$e_x\circ e_y=(-1)^{\sum_{i<j,\ ij\in E(G)}x_{i1}y_{j1}}e_xe_y$$
where the product on the right is the ordinary tensor product multiplication. All these graphs give the same associator. Yet their left spans satisfy
$$U\mathcal V_G U^*=\mathcal V_{G'}\ \text{for some unitary }U\qquad\Longleftrightarrow\qquad G\simeq G'$$
so we can recover every edge up to a permutation of the factors.
\end{samepage}

For the empty graph the odd algebra is the tensor power of the complexified octonions. Its left span has projective unitary normalizer $SO(7)^d\rtimes S_d$. Marking the line of the unit reduces this to $G_2^d\rtimes S_d$, where $G_2$ acts by real octonion automorphisms. Which unit vectors $v$ can replace the unit? Requiring $X\to Xv$ to be isometric on the left span and imposing
$$\langle [XY,Z]v,v\rangle=0\qquad(X,Y,Z\in\mathcal V)$$
gives exactly the tensors of real unit vectors up to an overall phase. They form a single orbit of lines under the normalizer.

Finally let $m_L,m_R$ denote the $2$ bracketings of a triple product in this tensor power. We obtain
$$m_Lm_R^*|_{F_j}=8^{2d}4^{-j}I,\qquad 0\le j\le d$$
where $F_j$ is spanned by the basis tensors with exactly $j$ imaginary factors. Multiplication from $F_i\otimes F_j$ to $F_k$ can involve several independent maps. We separate them by inserting an imaginary unit between the inputs and summing over its possible values.

The paper is organized as follows. In Sections 1-2 we decompose convolution into central Fourier sectors and count tables with a prescribed left action. Sections 3-5 deal with inversion, the obstruction at exponent $3$ and quadratic spaces. In Sections 6-7 we study labeled translations and unordered operator lines. Sections 8-9 concern the multiplication algebras, the left span and evaluation. In Sections 10-11 we treat octonion products, graph recovery and multiplication channels. Section 12 describes the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Fourier analysis on a finite loop}

A loop is a set with a product, a unit and bijective left and right translations. A Moufang loop satisfies $(xy)(zx)=(x(yz))x$. Let $Z$ be a subgroup of the center of a finite loop $L$ and put $m=\#Z$. The elements of $Z$ commute with all of $L$ and associate in each position. In particular $Z$ is abelian.

Write $Z$ additively and choose a representative $s(x)$ in each grade $x\in Q=L/Z$, with $s(1)=1$. The normalized factor $c$ is defined by $s(x)s(y)=c(x,y)s(xy)$, where juxtaposition with a central element denotes its action. Thus
$$(z,x)(w,y)=(z+w+c(x,y),xy)$$
for $z,w\in Z$ and $x,y\in Q$. Conversely every normalized table, meaning one with zero unit row and column, defines a loop of this form for a loop $Q$. The loop algebra has orthonormal basis $\delta_a$ with product $\delta_a\delta_b=\delta_{ab}$. Its bilinear convolution is denoted by $*$. In studying centrality one can use the character theory of the whole quasigroup, as in Smith \cite{Smith}. Here we need only the ordinary characters of $Z$.

\begin{samepage}
\begin{theorem}[Central splitting]\label{split}
The central Fourier transform and its inverse are
$$\widehat f_\chi(x)=\frac1{\sqrt m}\sum_{z\in Z}\chi(z)f(z,x),\qquad f(z,x)=\frac1{\sqrt m}\sum_{\chi\in\widehat Z}\overline{\chi(z)}\widehat f_\chi(x)$$
for $x\in Q$. The transform is unitary and convolution becomes
$$\widehat{(f*g)}_\chi(t)=\sqrt m\sum_{xy=t}\chi(c(x,y))\widehat f_\chi(x)\widehat g_\chi(y)$$
for $t\in Q$ and $\chi\in\widehat Z$. Consequently the complex loop algebra is the direct sum of the twisted loop algebras with factors $\chi\circ c$.
\end{theorem}
\end{samepage}

\begin{proof}
Apply character orthogonality on each fiber for inversion and the norm. The contribution from a fixed pair of grades to the transformed convolution is
$$\frac1{\sqrt m}\sum_{z,w\in Z}\chi(z+w+c(x,y))f(z,x)g(w,y)=\sqrt m\,\chi(c(x,y))\widehat f_\chi(x)\widehat g_\chi(y)$$
since the character splits into $3$ factors and each input sum contributes $\sqrt m$. Multiplying the unitary transform by $\sqrt m$ now gives a multiplicative isomorphism to the direct sum with unscaled products.
\end{proof}

Changing the section by $b(x)$ adds $b(x)+b(y)-b(xy)$ to $c(x,y)$ and multiplies the transform in grade $x$ by $\overline{\chi(b(x))}$. The normalization therefore does not depend on the section.

Which sectors are associative? Suppose first that $Q$ is a group. Define $H\leq Z$ to be generated by all
$$d(u,v,x)=c(u,v)+c(uv,x)-c(v,x)-c(u,vx)$$
as $u,v,x$ run through $Q$.

\begin{samepage}
\begin{proposition}
A sector is associative precisely when its character belongs to
$$H^\perp=\{\chi\in\widehat Z:\chi|_H=1\},\qquad \#H^\perp=\#(Z/H)$$
so the index set is the character group of $Z/H$. Every homomorphism from $\mathbb C[L]$ into an associative algebra factors uniquely through $\mathbb C[L/H]$.
\end{proposition}
\end{samepage}

\begin{proof}
In a fixed sector the $2$ bracketings are related by
$$(e_u e_v)e_x=\chi(d(u,v,x))\,e_u(e_v e_x)$$
for the twisted basis $e_u$. Thus associativity is equivalent to triviality of $\chi$ on the generators of $H$. The quotient $L/H$ is associative. In an associative image every triple product agrees with its reassociation. The $2$ resulting basis vectors differ by translation by $d(u,v,x)$. Multiplication by a right inverse of the second basis vector in the loop identifies the image of this central element with that of the unit. This holds for all generators, so images are constant on $H$-cosets. The resulting factor map is multiplicative on basis vectors and unique by surjectivity.
\end{proof}

If $Q$ is nonassociative, some triple gives distinct grades under the $2$ bracketings. The corresponding basis vectors remain distinct in every sector.

Consider the $16$ signed octonion units $O_{16}$. For the quaternion units $i,j,k$ and the doubling unit $\ell$ we have
$$(ij)\ell=k\ell,\qquad i(j\ell)=-k\ell$$
so every homomorphism to a group identifies $-1$ with $1$. Thus the matrix coefficients of ordinary unitary representations are even. To retain the odd functions we use the translations.

With $L_x(z)=xz$ and $R_x(z)=zx$ we have
$$L_{xy}R_x=R_xL_xL_y$$
by the Moufang identity. Thus $L_iL_j$ is conjugate to $L_k$, although the $2$ permutations take opposite values at $\ell$.

For the central subgroup $\{\pm1\}$ put
$$p_x=\frac{\delta_x+\delta_{-x}}2,\qquad q_x=\frac{\delta_x-\delta_{-x}}2$$
so that $\delta_x=p_x+q_x$. Multiplication gives
$$p_x*p_y=p_{xy},\qquad q_x*q_y=q_{xy},\qquad p_x*q_y=q_x*p_y=0$$
with $p_{-x}=p_x$ and $q_{-x}=-q_x$. The $8$ pairs $\{x,-x\}$ form the additive group $\mathbb F_2^3$. Thus the even part gives the ordinary Fourier transform on this group. In the odd part the $8$ vectors $q_x$, one for each basis unit, multiply like the octonions. As complex algebras we obtain
$$\mathbb C[O_{16}]\simeq\mathbb C^8\oplus(\mathbb O\otimes_{\mathbb R}\mathbb C)$$
and the entire failure of associativity lies in the second summand.

\section{Counting tables with a given left action}

Continue with a group $Q$. Write $E=Z^Q$ for the additive group of functions and $T_v f(x)=f(vx)$. Let $c_u(x)=c(u,x)$ and write $[u,f](z,x)=(z+f(x),ux)$. These permutations compose according to
$$[u,f][v,g]=[uv,g+T_v f]$$
for $u,v\in Q$ and $f,g\in E$. Let $G(c)$ be generated by all left translations and mark its identity point and the subgroup of constant central translations. We allow a common relabeling of $Z$.

In the left translation version of Baer's correspondence \cite{Baer}, the rows form a transversal to the stabilizer of the unit, since $L_x(1)=x$. We ask what remains when we forget the transversal.

\begin{samepage}
\begin{theorem}\label{kernel}
Let $K$ be the smallest subgroup of $E$ containing the constants and every $c_v+T_v c_u-c_{uv}$ and stable under all $T_w$. Then
$$G(c)=\{[u,c_u+k]:u\in Q,\ k\in K\}$$
where $k$ varies independently in each grade. The actions for $c,c'$ are conjugate by a map preserving the distinguished point and central subgroup precisely when there are group identifications of $Q$ and of $Z$ such that, after transport, $K=K'$ and for one function $h:Q\to Z$ with $h(1)=0$,
$$c'_u-c_u-T_u h+h\in K$$
for every $u\in Q$.
\end{theorem}
\end{samepage}

\begin{proof}
The displayed set is finite, closed under composition and contains the generators. For the reverse inclusion compare the product of lifts with the lift of the product by applying the latter's inverse on the left. In symbols,
$$[uv,c_{uv}]^{-1}[u,c_u][v,c_v]=[1,c_v+T_v c_u-c_{uv}]$$
so each defect occurs as a vertical element. Conjugations by lifts realize all shifts and the constants are present from the start. Thus all vertical elements in $K$ occur. The action on orbits of the marked central subgroup is the left regular group of $Q$. A pointed conjugacy of regular actions gives a group isomorphism, by evaluating each translated point at the unit. Equivariance for the central translations then forces the remaining map to be $(z,x)\to (z+h(x),x)$. Conjugation by this map fixes every vertical permutation and adds $T_u h-h$ to the function of a lift of $u$. Equality of the resulting cosets proves both implications.
\end{proof}

There is a finite counting procedure even when the quotient is nonabelian. We count normalized tables in fixed coordinates, with $G(c')=G(c)$ as actual subgroups. For the enumeration of central extensions up to isomorphism, Daly and Vojt\v echovsk\'y \cite{DV} use orbits of cocycles modulo coboundaries. Our extra condition fixes a permutation group. We impose it by M\"obius inversion on a lattice of subgroups, in the sense of Rota \cite{Rota}.

\begin{samepage}
\begin{theorem}
Let $\mathcal L$ be the lattice of shift-stable subgroups of $K$ containing the constants. For $J\in\mathcal L$ let $b(J)$ count the choices $f_u\in K$ with $f_1=0$, $f_u(1)=0$ and
$$c_v+f_v+T_v(c_u+f_u)-c_{uv}-f_{uv}\in J$$
for all $u,v$. The number of normalized tables in the specified action is
$$\#\{c':G(c')=G(c)\}=\sum_{J\in\mathcal L}\mu(J,K)b(J)$$
where $\mu$ is the incidence M\"obius function. This remains valid for Moufang tables when the Moufang equations are imposed in each count.
\end{theorem}
\end{samepage}

\begin{proof}
Equality of actions forces the unique row differences $f_u=c'_u-c_u$ into $K$. Conversely these row conditions ensure inclusion of actions. By Theorem~\ref{kernel} the extra constraints count precisely the rows whose generated vertical kernel is contained in $J$. Writing $a(I)$ for the number with vertical kernel exactly $I$, we obtain
$$b(J)=\sum_{I\le J}a(I),\qquad a(K)=\sum_{J\le K}\mu(J,K)b(J)$$
by inversion. Kernel $K$ gives equality of the groups since all grades occur. A fixed additional condition on tables restricts every term of the same triangular system.
\end{proof}

Each $b(J)$ is a linear congruence count in finite abelian groups. The Moufang condition on a table $b$ adds only the equations
$$b(u,v)+b(w,u)+b(uv,wu)=b(v,w)+b(u,vw)+b(uvw,u)$$
for $u,v,w\in Q$. Thus each count is zero or the order of the kernel of a homomorphism. Elementary divisors and integer linear equations suffice. The number of systems to solve depends on the size of the lattice.

\begin{samepage}
\begin{example}
Take $Z=\mathbb F_2$ and $Q=\{1,u\}$ cyclic of order $2$. The only free entry is $c(u,u)$, the central coordinate of the square of a lift of $u$. The groups are
$$c(u,u)=0:\quad\mathbb Z_2\times\mathbb Z_2,\qquad c(u,u)=1:\quad\mathbb Z_4$$
with $K$ consisting of the constants in both cases. Normalization forces all row changes in $K$ to vanish. The actions are therefore different, as also follows from the exponents.
\end{example}
\end{samepage}

To count orbits, let $\mathcal N$ be the normalizer of $G(c)$ among permutations fixing the unit and preserving the subgroup of constant translations. Its elements have the form
$$\phi(z,x)=(\beta z+h(x),\alpha x), \qquad \alpha\in\operatorname{Aut}(Q),\quad \beta\in\operatorname{Aut}(Z),\quad h(1)=0$$
Indeed the induced permutation on the fibers normalizes the regular action and fixes its identity, hence induces an automorphism of $Q$. Conjugation of constant translations gives $\beta$. These candidates can be tested for membership by conjugating the generators and applying Theorem~\ref{kernel}.

\begin{samepage}
\begin{corollary}[Counting isomorphism classes]
For each $\phi\in\mathcal N$ define $b_\phi(J)$ by adding to the count $b(J)$ the conditions on the table $t=c+f$
$$t(\alpha u,\alpha v)=\beta t(u,v)+h(uv)-h(u)-h(v)$$
for every $u,v\in Q$. The number of isomorphism classes with the given pointed action and marked central subgroup, allowing relabeling of this subgroup, is
$$\frac{1}{\#\mathcal N}\sum_{\phi\in\mathcal N} \sum_{J\in\mathcal L}\mu(J,K)b_\phi(J)$$
and the same formula holds with the Moufang equations imposed throughout.
\end{corollary}
\end{samepage}

\begin{proof}
Transport of multiplication by $\phi$ preserves the family with left group $G(c)$ and fixed quotient and kernel laws. For a table $t$ write $*_t$ for the product. A fixed table satisfies
$$\phi((z,u)*_t(w,v))=\phi(z,u)*_t\phi(w,v)$$
and comparison of the central coordinates gives the condition defining $b_\phi(J)$. Every isomorphism of $2$ such tables preserving the marked subgroup conjugates their left groups and their constant translations, hence belongs to $\mathcal N$. Every pointed action in the specified conjugacy class can first be transported to the given one. Inversion on $\mathcal L$ counts fixed tables with exact kernel $K$ for each $\phi$, and the orbit counting lemma gives the result.
\end{proof}

\section{Binary cubics and inversion}

Take $V=\mathbb F_2^n$, $Z=\mathbb F_2^s$, and a normalized square-free polynomial map $P:V\to Z$ of degree at most $3$, with $P(0)=0$. Put
$$C(a,b)=P(a+b)+P(a)+P(b),\qquad A(a,b,x)=C(a+b,x)+C(a,x)+C(b,x)$$
for the second and third derived forms in the combinatorial polarization of Ward \cite{Ward}. Expanding the monomials shows that $A$ is alternating and trilinear. For coefficients $p_I\in Z$ put
$$q_a(b)=\sum_i p_i a_i b_i+\sum_{i<j}p_{ij}a_i b_j+ \sum_{i<j<k}p_{ijk}(a_i a_j b_k+a_i a_k b_j+a_j a_k b_i)$$
for $a,b\in V$. Inspection of the monomials gives
$$q_a(a)=P(a),\qquad q_a(b)+q_b(a)=C(a,b),\qquad q_{a+b}=q_a+q_b+A(a,b,-)$$
for each pair $a,b$. By construction $q_a$ is linear in the second argument. The extension $L_P$ uses $c(a,b)=q_a(b)$. These $3$ identities compute its square, commutator and associator. The change between $(xy)(zx)$ and $((xy)z)x$ is $A(a+b,c,a)$ in the grades $a,b,c$. The change to $(x(yz))x$ is $A(a,b,c)$, the same vector. Thus the loop is Moufang. For a single sign this recovers the description of code loops in terms of squares, commutators and associators studied by Chein and Goodaire \cite{CG}. The link with doubly even codes is explained by Vojt\v echovsk\'y \cite{VC}. For the classification by square maps see O'Brien and Vojt\v echovsk\'y \cite{OV}.

\begin{samepage}
\begin{lemma}\label{gauge}
The loops $L_P,L_{P'}$ are isomorphic with the central kernel preserved as a subgroup if and only if
$$P'(\alpha a)=\beta P(a)\qquad(a\in V)$$
for some $\alpha\in\mathrm{GL}(V)$ and $\beta\in\mathrm{GL}(Z)$.
\end{lemma}
\end{samepage}

\begin{proof}
An isomorphism identifies the quotient and kernel linearly and preserves squares. Conversely align $P$ using the $2$ linear maps. The difference of the factors has zero diagonal, zero commutator and zero associator. Its extension is an abelian group of exponent $2$. Lift a basis of the quotient and extend linearly in this group. For the resulting section $(h(a),a)$ the group law reads
$$q'_a(b)-q_a(b)=h(a)+h(b)+h(a+b)$$
in the aligned coordinates. Changing the lifts by this function gives the required isomorphism. This argument also works for any other normalized factors with the indicated $3$ polars.
\end{proof}

For the construction of factor tables directly from binary codes see Nagy and Roberts \cite{NR}. The factor identities and the associated operator dimensions in small binary spaces are checked by \texttt{foundation.py}.

Let $M$ be the image of the map $\bigwedge^2 V\to\operatorname{Hom}(V,Z)$ that sends $a\wedge b$ to $A(a,b,-)$. The group $K$ of Section 2 is the direct sum of the constant functions and $M$. Indeed the defects defining $K$ are precisely the contractions up to constants, and translation of a linear function adds a constant.

\begin{samepage}
\begin{theorem}\label{shears}
After linear identifications of $V$ and $Z$ the pointed actions are conjugate if and only if $M=M'$ and there exists an alternating bilinear map $B:V^2\to Z$ satisfying
$$q'_a-q_a+B(a,-)\in M$$
for every $a\in V$. The group order is $2^{s+n+\dim M}$. Marking also the inversion permutation recovers the extension up to isomorphism preserving the kernel.
\end{theorem}
\end{samepage}

\begin{proof}
In the conjugacy criterion subtract the value at zero. The change of coordinates now contributes
$$B(a,x)=h(x+a)+h(x)+h(a)$$
which is linear in $x$ because the remaining terms are linear. Symmetry gives linearity in $a$ and the diagonal vanishes. Conversely a prescribed alternating bilinear map has a quadratic refinement by taking its entries above the diagonal as the coefficients of the quadratic monomials. This proves the criterion. Counting the distinct cosets gives the order. Inversion acts on the fiber at $a$ by addition of $P(a)$. A pointed conjugacy matching inversion must therefore identify the $2$ square maps. Apply Lemma~\ref{gauge}. The converse follows from functoriality of inversion.
\end{proof}

\begin{samepage}
\begin{corollary}
For a single central sign put $R=\operatorname{rad}A$ and $R'=\operatorname{rad}A'$. Before adjoining inversion the pointed actions with marked signs are conjugate exactly when
$$\alpha R=R',\qquad P'(\alpha r)=P(r)\quad(r\in R)$$
for some $\alpha\in\mathrm{GL}(V)$. Thus $(V,R,P|_R)$ is a complete invariant up to linear equivalence.
\end{corollary}
\end{samepage}

\begin{proof}
Here $M=R^\perp$ by annihilators. Equality of the shear spaces identifies $R$. For $r\in R$ we get
$$P'(r)-P(r)=q'_r(r)-q_r(r)+B(r,r)=0$$
since $B$ is alternating and each element of $M$ vanishes on $R$. Conversely the difference $q'_a(r)-q_a(r)$ on $V\times R$ is bilinear by the third polar identity. On $R\times R$ it is alternating by equality of the restricted squares. Complete a basis of $R$ to one of $V$, impose the prescribed columns, use symmetry for the matching rows and set the remaining square block to zero. The resulting alternating form gives the required correction.
\end{proof}

The fiber of pointed data is thus the set of all normalized cubics with that radical and that restriction, modulo the stabilizer of the radical and the restricted cubic. It is not in general a single orbit.

We can also forget the subgroup of central translations by finding a kernel common to all binary presentations of the same loop. Put
$$W=\langle P(a):a\in V\rangle\ \le Z,\qquad G^{(2)}=\langle g^2:g\in G(c)\rangle$$
so that the first group records squares of loop elements and the second records squares of permutations.

\begin{samepage}
\begin{theorem}[Intrinsic kernel]\label{intrinsic-kernel}
For every vector-valued binary cubic we have
$$G^{(2)}=\{[0,w]:w\in W\}$$
where $w$ stands for the constant function. The pointed group action and the inversion permutation determine the isomorphism class of the loop, even across presentations of different central dimensions. With inversion omitted, Theorem~\ref{shears} still tests pointed conjugacy if one uses $G^{(2)}$ as the marked subgroup and its orbit space as the quotient.
\end{theorem}
\end{samepage}

\begin{proof}
Each coefficient of $P$ lies in $W$, by summing evaluations on subsets of its set of indices. Thus $q_a$ and every member of $M$ take values in $W$. Writing $g$ for a group element, we get
$$
\begin{aligned}
g(z,x)&=(z+b+q_a(x)+\xi(x),x+a)\\
g^2(z,x)&=(z+P(a)+\xi(a),x)
\end{aligned}
$$
for some $b\in Z$, $a\in V$ and $\xi\in M$. Taking $\xi=0$ gives the generators of $W$. This proves the assertion about $G^{(2)}$, a characteristic subgroup.

Choose a complement $U$ to $W$ in $Z$. Rewriting the coordinates gives a binary presentation with kernel $W$, quotient $V\oplus U$ and cubic $\widetilde P(a,u)=P(a)$. Indeed the factor has values in $W$ and ignores $U$ in both arguments. The orbit space of $G^{(2)}$ carries the regular translation action of $V\oplus U$, whose zero is given by the distinguished point. The quotient addition is therefore intrinsic. On each orbit inversion translates by the unique element of $G^{(2)}$ labeled by $\widetilde P$ at that orbit. This recovers the cubic up to linear changes on both spaces. Lemma~\ref{gauge} gives the loop, and every loop isomorphism preserves these data. Without inversion the same characteristic subgroup allows the pointed conjugacy test of Theorem~\ref{shears}. If $W=0$, the action is the regular action of an elementary abelian group and the assertions follow directly.
\end{proof}

For example, adjoining a central elementary abelian direct factor can enlarge the displayed kernel or the displayed quotient, according to the chosen presentation. The intrinsic construction places this factor in the quotient. It recovers the loop up to isomorphism, while a specific choice of the extra central directions requires additional data.

\section{Central signs and the case of exponent 3}

For an arbitrary binary center the common radical is the annihilator of the span of the scalar components of $M$. This annihilator forgets the way in which components are coupled.

\begin{samepage}
\begin{example}
Write $ijk$ for the coordinate volume on positions $i,j,k$. In dimension $5$ consider
$$(A_1,A_2)=(123,145),\qquad (A'_1,A'_2)=(123+145,124+235)$$
where both pairs have zero common radical. The first has contraction rank $6$. For the second rank we use the $10$ rows $(A'_1(e_i,e_j,-),A'_2(e_i,e_j,-))$.
\end{example}
\end{samepage}

Encode a covector by its bits, starting with the least significant bit.

In lexicographic order of the $10$ pairs, the rows of the second matrix are
$$(4,8),(2,0),(16,2),(8,0),(1,16),(0,1),(0,4),(0,0),(0,2),(1,0)$$
of which $9$ are nonzero and independent by elimination. The individual components span $5$ dimensions. In the first matrix the rows for $12,13,23$ give $3$ independent first components and those for $14,15,45$ give $3$ independent second components. Their individual components span all $5$ coordinates. Both forms arise by using the square-free cubic for each displayed triple. Hence the respective group orders are $2^{13}$ and $2^{16}$ although the restrictions to the common radical agree.

\begin{samepage}
\begin{proposition}
For $s=2$, if the common radical has codimension $t$, then
$$\lceil t/2\rceil\leq\dim M\leq\min\{2t,\tbinom t2\}$$
and more generally the $2$ linear bounds hold with $2$ replaced by $s$ for every $s\ge1$.
\end{proposition}
\end{samepage}

\begin{proof}
The contraction map factors through the exterior square of the quotient by the common radical and takes values in its dual tensored with $Z$. Moreover the scalar components of a basis of $M$ span the dual of this quotient.
\end{proof}

The programs \texttt{forms.cu} and \texttt{check.py} count pairs by rank, before identifying isomorphic shear spaces. We compare the rank distances in \texttt{forms.cu} with those in \texttt{distance.py}.

How far does the reconstruction by inversion in Section 3 extend? For a binary sign extension the two-sided inverse of $(s,a)$ is $(s+P(a),a)$. Inversion on each sign pair therefore recovers the missing square. At exponent $3$ the inverse is already fixed by the choice of additive coordinates in the following example. For background on loops of order $81$ see Nagy and Vojt\v echovsk\'y \cite{nagy}.

Let $V=\mathbb F_3^3$, put $W(a,b)=a_2b_3-a_3b_2$ and $B(a,b)=a_1b_2-a_2b_1$. For $j=0,1$ define $L_j$ on $V\times\mathbb F_3$ by
$$(a,s)(b,t)=(a+b,s+t+f_j(a,b)),\qquad f_j(a,b)=(a_1-b_1)W(a,b)+jB(a,b)$$
where $a,b\in V$ and $s,t\in\mathbb F_3$.

\begin{samepage}
\begin{proposition}
The Moufang loops $L_0,L_1$ have the same unit $(0,0)$ and satisfy
$$(a,s)^{-1}=(-a,-s),\qquad A_j(a,b,c)=\det[a\ b\ c],\qquad G(f_0)=G(f_1)$$
where $A_j$ is the central associator and the last equality is of permutation groups on the same points. Their unit stabilizers coincide. The algebra $\mathbb C[L_0]$ is commutative and $\mathbb C[L_1]$ is not.
\end{proposition}
\end{samepage}

\begin{proof}
Division is unique by solving first for the vector and then for the scalar. The inverse is $(-a,-s)$, which also equals the square. The difference between the $2$ bracketings in the last coordinate is
$$
\begin{aligned}
f_j(a,b)+f_j(a+b,c)-f_j(b,c)-f_j(a,b+c)
 &=c_1W(a,b)-b_1W(a,c)+a_1W(b,c)\\
 &=\det[a\ b\ c]\end{aligned}
$$
because the bilinear contribution cancels and $2=-1$. Write $T$ for the determinant. As $T(a+b,c,a)=T(a,b,c)$, the same reassociation as in Section 3 proves the Moufang identity.

Write $L^{(j)}_p$ for left translation by $p$ and $D_\xi(w,s)=(w,s+\xi(w))$. For elements $p,q$ of degrees $a,b$ we obtain
$$(L^{(j)}_{pq})^{-1}L^{(j)}_p L^{(j)}_q=D_{-T(a,b,-)},\qquad L^{(1)}_{(a,s)}=L^{(0)}_{(a,s)}D_{B(a,-)}$$
by substitution. Taking distinct coordinate vectors in the first identity gives all generators of the shear group. The second identity then gives equality of the $2$ left groups. In either group a shear can be moved past a left translation at the cost of a constant central translation. Hence every element has the form $L^{(j)}_p D_\xi$, with $p$ recovered by evaluation at the unit and then $\xi$ uniquely determined. The group has order $81\cdot27$ and the stabilizer order $27$.

The first factor is symmetric. The second has skew part $2B(a,b)$, nonzero on the first $2$ coordinate vectors. Delta functions multiply by the loop table, so commutativity distinguishes the $2$ complex algebras.
\end{proof}

\begin{samepage}
\begin{proposition}
For each integer $d\ge1$ the $d+1$ algebras
$$D_j=\mathbb C[L_0^{d-j}\times L_1^j],\qquad 0\le j\le d$$
are pairwise nonisomorphic of dimension $81^d$. Their underlying loops have identical pointed left actions, inversion and associators.
\end{proposition}
\end{samepage}

\begin{proof}
Use $d-j$ copies of $L_0$ and $j$ copies of $L_1$ in direct products. The observations are coordinatewise, and translations in a single coordinate are available by using units elsewhere. For an algebra $D$ let $I(D)$ be the two-sided ideal generated by commutators, retaining the original bracketing of products. The commutative quotient of $\mathbb C[L_0]$ has dimension $81$. In the second algebra some commutator has the form $\delta_w-\delta_{zw}$ with $z$ a generator of the central subgroup of order $3$. Right multiplication by $\delta_{w^{-1}}$ gives $\delta_1-\delta_z$. Thus the quotient identifies every central fiber, and projection onto $\mathbb C[V]$ proves that its dimension is exactly $27$.

For unital algebras $D,E$ we have
$$I(D\otimes E)=I(D)\otimes E+D\otimes I(E)$$
since the quotient by this sum is commutative and both summands lie in the ideal on the left. Indeed taking commutators in each embedded factor and multiplying by the other factor generates that sum. Consequently
$$\dim(D_j/I(D_j))=81^{d-j}27^j=3^{4d-j}$$
and these dimensions are pairwise distinct.
\end{proof}

The program \texttt{check\_operators.py} compares the original $2$ tables of order $81$ and their permutation groups.

\section{Quadratic spaces and cubic refinements}

We return to a single central sign. If the third polar of the square map is a ternary volume pulled back to $V$, we have a distinguished subspace of codimension $3$, namely its radical. We first count quadratic forms with a distinguished subspace of arbitrary codimension.

The classical invariant of Arf \cite{Arf} distinguishes the nonsingular types in characteristic $2$. Here the polar form may have a radical meeting the marked subspace. We count marked pairs by choosing a basis adapted to the distinguished subspace. In characteristic $2$ a quadratic form includes the diagonal terms. We retain the subspace as part of the data.

\begin{samepage}
\begin{theorem}\label{marked-count}

Let $F$ be any finite field of characteristic $2$. Write $N(r,c)$ for the number of linear isomorphism classes of triples $(V,q,S)$, where $q$ is an arbitrary homogeneous quadratic form, $S$ is a subspace of dimension $r$ and codimension $c$, and isomorphisms preserve both the form and the subspace. Then
$$\sum_{r,c\ge 0} N(r,c)x^r y^c = \frac{(1+x+x^2)(1+y+y^2)+xy} {(1-x^2)(1-y^2)(1-xy)(1-x)(1-y)}$$
and in particular $N(r,c)=N(c,r)$. This is a numerical symmetry, valid even with a degenerate polar form.

\end{theorem}
\end{samepage}

\begin{proof}

Let $B$ be the polar form, $D=\ker B$, $J=D\cap S$, and write $D=J\oplus H$ with dimensions $j,h$. In the symplectic quotient $V/D$, the image of $S$ is the orthogonal sum of a symplectic space $W$ of dimension $2a$ and an isotropic radical $K$ of dimension $k$. Choose lifts inside $S$. Split off $W$, pair a basis $e_i$ of $K$ with dual isotropic partners $f_i$ for the alternating form, and call the remaining symplectic space $U$ of dimension $2b$. Here isotropic refers to $B$ only. Thus
$$S=J\oplus W\oplus K,\qquad r=j+2a+k,\qquad c=h+2b+k$$
where all $5$ parameters are intrinsic. Conversely any integers $j,h,a,b,k\geq0$ occur by this block construction.

On a space where $B$ vanishes, $\sqrt q$ is linear by perfection. A nonzero restriction there can be put in coordinates with values $(1,0,\ldots,0)$ on a basis. Write $t(a)=1+[a>0]$. A nonsingular quadratic form on a symplectic space of dimension $2a$ has $t(a)$ classes. For completeness, each symplectic plane represents every scalar by scaling a vector of nonzero value. A pair of orthogonal planes therefore supplies a nonzero isotropic vector. Pair it with a dual vector and adjust that vector by the isotropic one to split off a hyperbolic plane. The last plane has a basis of values $(1,d)$ with pairing one. Replacing its second vector by that vector plus $z$ times the first changes $d$ by $z^2+z$. The image of this map has index $2$, and the plane is isotropic exactly in the zero coset. The $2$ types stay distinct after adjoining hyperbolic planes. Indeed, writing $Z(q)$ for the number of zeros, we have
$$Z(q\oplus H_0)=(\#F)Z(q)+(\#F-1)(\#F)^m$$
for a form $q$ of dimension $m$ and a hyperbolic plane $H_0$. Thus the new count determines the old one.

The restrictions of $q$ to $J$ and $D$ give $3$ cases.

\noindent\textit{Case 1. $q(D)=0$.} If $q(K)=0$, adjust the dual vectors by multiples of their respective $e_i$ to make all pairs hyperbolic. There are $t(a)t(b)$ choices. The type on $W$ is read on $S/\ker(B|_S)$, and the type on $U$ then follows from the total type on $V/D$. Indeed an anisotropic plane $H_1$ represents zero once and each other scalar $\#F+1$ times by scaling. Thus
$$Z(q\oplus H_1)=(\#F+1)(\#F)^m-(\#F)Z(q)$$
which again determines the old count.

If $q(K)\ne0$, arrange $q(e_1)=1$ with all other values on the basis of $K$ zero. Add multiples of $e_1$ to each basis vector of $W$ and $U$ to make their quadratic values zero. This preserves $B$ and $S$. Choose the dual vectors to $K$ afresh in the orthogonal complement of the modified $W\oplus U$. For $i>1$ kill $q(f_i)$ as above. The remaining value $q(f_1)$ has $2$ possibilities modulo $z^2+z$, distinguished by the type on $V/D$. This contributes $2[k>0]$.

\noindent\textit{Case 2. $q(J)\ne0$.} Here $j>0$. Add multiples of a vector of value $1$ in $J$ to clear the values on all other basis vectors. This gives one type.

\noindent\textit{Case 3. $q(J)=0$, $q(D)\ne0$.} Here $h>0$. Normalize on $H$ and use a vector there of value one to clear the values on $U$ and on all partners $f_i$. Inside $S$, if $q(K)=0$ there are $t(a)$ possibilities from $W$. Otherwise normalize on $K$, make $W$ hyperbolic and rechoose partners as in case 1 before clearing their values. This last choice gives a single type when $k>0$.

The restrictions to $D$, $J$ and $\ker(B|_S)$ and the indicated nonsingular types distinguish the cases. Assigning the stated values on an adapted basis realizes each choice. This gives
$$t(a)t(b)+2[k>0]+[j>0]+[h>0]\bigl(t(a)+[k>0]\bigr)$$
for these parameters. Summing against $x^{2a+k+j}y^{2b+k+h}$ gives the stated fraction. The adapted bases also produce an isometry for any $2$ matching inputs, using the same fixed representative of the nonzero coset in each terminal plane.

\end{proof}

We apply Theorem~\ref{marked-count} to cubics. For $F=\mathbb F_2$, fix a third polar $A=\pi^*\det_3$ with $\pi$ onto and $S=\ker\pi$. Its stabilizer is the full stabilizer of $S$, since $\operatorname{GL}_3(2)$ preserves the volume. Pass from the cubic $P$ to the function
$$q=P+\mathbf 1_{V-S}=P+1+\prod_{i=1}^3(1+\pi_i)$$
where $\pi_i$ are the quotient coordinates. The only cubic term of the indicator is $\pi_1\pi_2\pi_3$, whose third polar is $\pi^*\det_3$. Adding the indicator therefore removes the third polar. The result has degree at most $2$ with zero constant term, and adding the same indicator recovers the original cubic. Since the indicator depends only on $S$, the bijection is equivariant under the stabilizer of $S$. Extracting the coefficient of $y^3$ gives
$$\sum_{r\ge0}N(r,3)x^r = \frac{5+6x+6x^2+2x^3+x^4}{(1-x)^2}$$
and hence
$$N(0,3)=5,\qquad N(1,3)=16,\qquad N(2,3)=33,\qquad N(n-3,3)=20n-68\quad(n\ge6)$$
for the cubic orbit counts in dimensions $3,4,5$ and $n\ge6$, respectively. For $3\le n\le8$ this reads
$$
\begin{array}{|c|rrrrrr|}\hline
n&3&4&5&6&7&8\\ \hline
N(n-3,3)&5&16&33&52&72&92\\ \hline
\end{array}
$$
in agreement with the entries for form $123$ in Table 2 of O'Brien and Vojt\v echovsk\'y \cite{OV}. The generalization to arbitrary finite fields of characteristic $2$ concerns quadratic pairs. The indicator argument uses the binary quotient.

If an explicit twist correction is needed, first align the $2$ binary cubics by the adapted bases. For normalized binary twists with the standard code-loop polarization identities, their difference $d$ now has zero associator, commutator and diagonal. The extension with factor set $d$ is an elementary abelian group. Lift a basis by $(e_i,0)$ and extend linearly in this group. The resulting section $(x,h(x))$ gives
$$d(x,y)=h(x)+h(y)+h(x+y)$$
for all $x,y$. To compute $h(x)$, add the chosen lifts successively, accumulating $d$ on each partial sum and the next basis element. See \texttt{check\_quadratic\_pairs.py} for an independent enumeration in small dimensions. The computation tests only the orbit counts.

\section{Labeled multiplication operators}

We return to the individual translations in a Fourier sector of Section 1. Only the labels need to associate, so we can work with arbitrary phases.

Let $G$ be a finite group with unit $1$. Write $\mathbb T$ for the complex numbers of modulus one. Fix a function $\alpha:G\times G\to\mathbb T$ with $\alpha(1,a)=\alpha(a,1)=1$. On the Hilbert space with orthonormal basis $(e_a)_{a\in G}$ define the bilinear product and the left operators by
$$e_a e_b=\alpha(a,b)e_{ab},\qquad L^\alpha_a e_b=\alpha(a,b)e_{ab}$$
for all $a,b\in G$. Left and right multiplication by each basis vector are unitary. The unit is $e_1$.

Put
$$\omega_\alpha(a,b,c)= \frac{\alpha(a,b)\alpha(ab,c)}{\alpha(b,c)\alpha(a,bc)}$$
for the ratio of the $2$ bracketings, with the left bracketing in the numerator. In particular $(L^\alpha_{ab})^{-1}L^\alpha_a L^\alpha_b$ is diagonal with entry $\alpha(a,b)/\omega_\alpha(a,b,c)$ at $e_c$.

\begin{samepage}
\begin{definition}
$2$ labeled left families are projectively equivalent if a unitary $U$ and a map $\lambda:G\to\mathbb T$ satisfy
$$U L^\alpha_a=\lambda(a)L^\beta_a U$$
for every $a$. In strict equivalence $\lambda$ is identically one. For either definition a prescribed group isomorphism of labels can first be applied by pulling back $\beta$.
\end{definition}
\end{samepage}

The label $1$ forces $\lambda(1)=1$. For a normalized function $\lambda$ put $(\partial\lambda)(a,b)=\lambda(a)\lambda(b)/\lambda(ab)$. If $\alpha=(\partial\lambda)\beta$, the diagonal map $e_b\to \lambda(b)e_b$ preserves the product from the first space to the second. A general intertwining unitary can move $e_1$. This introduces one additional operation.

For $k\in G$ put
$$\beta_k(a,b)=\frac{\beta(a,bk)\beta(b,k)}{\beta(ab,k)} =\frac{\beta(a,b)}{\omega_\beta(a,b,k)}$$
so that both unit conditions hold. Evaluating the left operators at $e_k$ gives the orthonormal basis $(\beta(b,k)e_{bk})_{b\in G}$ and the factor $\beta_k$.

This change of unit is the phase version of a left principal isotope, as in Dr\'apal \cite{DraL}. In a loop, fix $e$ and put $x\circ y=(x/e)y$, where $(x/e)e=x$. Then $L^\circ_x=L_{x/e}$, so the set of left translations stays the same.

\begin{samepage}
\begin{theorem}
For fixed normalized $\lambda$, an intertwining unitary exists exactly when
$$\alpha=(\partial\lambda)\beta_k$$
for some $k\in G$. In fact the space of all linear intertwiners for these scalars has a basis of monomial unitaries indexed by the admissible $k$.
\end{theorem}
\end{samepage}

\begin{proof}
Let $U$ be a linear intertwiner and write $Ue_1=\sum_k v_k e_k$. Then
$$Ue_b=\lambda(b)\sum_k v_k\beta(b,k)e_{bk}$$
for every $b\in G$. In the equality $U L^\alpha_a e_b=\lambda(a)L^\beta_a Ue_b$, the coefficient of $e_{abk}$ gives
$$v_k\alpha(a,b)\lambda(ab)\beta(ab,k) =v_k\lambda(a)\lambda(b)\beta(b,k)\beta(a,bk)$$
for each $k$ separately, since left multiplication by $ab$ is bijective and the labels associate. Every $k$ with $v_k\ne0$ therefore satisfies the condition. Conversely, for each admissible $k$ the map $e_b\to \lambda(b)\beta(b,k)e_{bk}$ is a unitary intertwiner by the same calculation. Their values on $e_1$ are linearly independent, and the displayed formula for $Ue_b$ proves spanning.
\end{proof}

\begin{samepage}
\begin{corollary}
For a finite group grading with factor $\beta$, the right nucleus is
$$N_r=\operatorname{span}\{e_k:\omega_\beta(a,b,k)=1\text{ for all }a,b\in G\}$$
and the strict self-intertwiners are the right multiplications $R_v$ with $v\in N_r$.
\end{corollary}
\end{samepage}

\begin{proof}
Apply the theorem with $\alpha=\beta$ and $\lambda=1$. Right multiplication by a vector commutes with every left multiplication exactly when the vector belongs to the right nucleus.
\end{proof}

For different phase tables the change of evaluation can use a vector outside the right nucleus.

The program \texttt{check\_operators.py} compares the shift criterion with the intertwining equations for the cyclic group of order $3$.

\section{Operator lines for binary cubics}

Return to the extension of Section 3 with $V=\mathbb F_2^n$ and $Z=\mathbb F_2$. Thus $P:V\to\mathbb F_2$ has degree at most $3$, $P(0)=0$, and its second and third polars are $C$ and $A$. Recall that the factor $q_a(b)$ is linear in $b$ and satisfies
$$q_a(a)=P(a),\qquad q_a(b)+q_b(a)=C(a,b),\qquad q_{a+b}=q_a+q_b+A(a,b,-)$$
where the last equality is an identity of linear forms. For $\alpha(a,b)=(-1)^{q_a(b)}$ the ratio $\omega_\alpha$ is $(-1)^{A(a,b,c)}$ at $(a,b,c)$. Denote the algebra with this factor by $D_P$. It is the sign sector of the loop on $\mathbb F_2\times V$ with product $(s,a)(t,b)=(s+t+q_a(b),a+b)$.

By Lemma~\ref{gauge}, $2$ normalized binary factors with identical square, commutator and associator exponents differ by a symmetric $2$-cocycle of the form $h(a)+h(b)+h(a+b)$. A diagonal sign change of basis realizes this correction projectively. We can therefore compute in the representative of Section 3.

Write $L_a=L^\alpha_a$ and let $D_\xi e_x=(-1)^{\xi(x)}e_x$ for $\xi\in V^*$. Evaluating on each basis vector gives
$$L_a^2=(-1)^{P(a)}I,\qquad L_a L_b=(-1)^{q_a(b)}L_{a+b}D_{A(a,b,-)}$$
for $a,b\in V$. As $A$ is symmetric in characteristic $2$, it follows that
$$L_a L_b L_a^{-1}L_b^{-1}=(-1)^{C(a,b)}I$$
and this commutator survives independent complex phases.

Morier-Genoud and Ovsienko \cite{MO} recover the complex graded algebra $D_P$ from the commutation graph with its labels in $V$. Their change of basis by powers of $\mathrm i$ gives the converse for the operator lines as well.

\begin{samepage}
\begin{theorem}
In fixed binary coordinates let $L^P\sim L^{P'}$ denote projective equivalence over $\mathbb C$ of the labeled left families for the normalized cubics $P,P'$. Then
$$L^P\sim L^{P'}\quad\Longleftrightarrow\quad C_P=C_{P'}\quad\Longleftrightarrow\quad P+P'\in V^*$$
where $C_P,C_{P'}$ are the commutator functions. Strict equivalence, or even projective equivalence with scalars restricted to signs, forces $P=P'$.
\end{theorem}
\end{samepage}

\begin{proof}
The commutator identity gives the first implication. Equality of the $2$ polars is additivity of $P+P'$, which is linearity over the binary field. Conversely write the difference as $\sum_i d_i a_i$ and put $\lambda(a)=\mathrm{i}^{\sum_i d_i a_i}$ using ordinary integer representatives in the exponent. Then
$$(\partial\lambda)(a,b)=(-1)^{\sum_i d_i a_i b_i}$$
which is precisely the ratio of the $2$ factors in our representative. Section 6 with $k=0$ gives equivalence. The final assertions follow from the operator squares since signs square to one.
\end{proof}

Thus $n$ independent binary square readings suffice and are necessary for exact recovery in fixed labels from the projective family by binary queries. Indeed the fiber is $P+V^*$. For a basis $v_1,\ldots,v_n$ the readings are
$$L_{v_i}^2=(-1)^{P(v_i)+\ell(v_i)}I\qquad(1\le i\le n)$$
for the translate $P+\ell$. They recover the $n$ bits of $\ell$, and fewer binary answers cannot distinguish $2^n$ possibilities. Allowing arbitrary linear relabeling can identify several of these possibilities.

For example $P(x)=x_1x_2x_3$ on $\mathbb F_2^3$ has weight one and $P(x)+x_1$ has weight $3$. Their projective families agree up to equivalence, and their signed loops are distinguished by the number of elements whose square is the central sign. Even the complex graded algebras are isomorphic by the diagonal change above. The signed loop depends on its distinguished real basis.

We now retain only the unordered set $\mathcal P$ of complex lines spanned by the individual left operators. Each line contains a unitary $U_i$, unique up to phase. The lines are distinct by evaluation at the unit. Index them temporarily by a set $I$, with no prescribed group law. The commutation matrix $B$ and the relation space $D$ are defined by
$$U_i U_j=(-1)^{B_{ij}}U_j U_i,\qquad D=\left\{t\in\mathbb F_2^I: \prod_{i\in I}U_i^{t_i}\text{ is scalar}\right\}$$
where the product uses any fixed order on $I$. Changing the order or the phases has no effect on $D$. The lines generate an elementary abelian group in the projective unitary group since each square is scalar. Thus $D$ is a binary linear subspace. For Pauli operators, $B$ is the binary commutation form of Dehaene and De Moor \cite{DD}. The pair $(B,D)$ records the anticommutation graph and the product relations, as in the criterion for Clifford equivalence of Pauli generators in Aguilar, Cichy, Eisert and Bittel \cite{ACEB}. For our lines we can sometimes recover $D$ from $B$.

\begin{samepage}
\begin{theorem}[Unordered operator lines]\label{unordered-lines}
For $2$ sets $\mathcal P,\mathcal P'$ of lines coming from binary cubics, a unitary $U$ with $U\mathcal P U^*=\mathcal P'$ exists if and only if there is a bijection $\sigma:I\to I'$ satisfying
$$B'_{\sigma(i)\sigma(j)}=B_{ij}\quad(i,j\in I),\qquad \sigma_*D=D'$$
where $(\sigma_*t)_{\sigma(i)}=t_i$. If the third polar on one side has zero radical, the first condition suffices. It amounts to isomorphism of the graphs joining anticommuting pairs, with all vertices retained.
\end{theorem}
\end{samepage}

\begin{proof}
Necessity holds by conjugation. For sufficiency identify the sets of indices by the given bijection. Their cardinality $2^n$ also fixes the dimension of each Hilbert space. Let $E=\mathbb F_2^I/D$. Choose indices giving a basis of $E$ and rephase the corresponding unitaries on both sides to square to the identity. In a fixed order their binary monomials have identical multiplication and adjoint rules on both sides, by the commutation relations.

Every nonscalar monomial has trace zero. In the original homogeneous basis each monomial has, up to phase, the form
$$X_aD_\xi,\qquad X_a e_x=e_{x+a},\qquad (a,\xi)\in V\oplus V^*$$
since $L_a=X_aD_{q_a}$. A nonzero translation has no fixed points, and a nontrivial binary character sums to zero. Consequently the ordered monomials are orthogonal for the trace inner product, since distinct elements of $E$ have nonscalar quotient. Matching these $2$ bases defines a trace-preserving $*$-isomorphism of the generated matrix subalgebras. It takes each original line to its mate by its expression in $E$. It is implemented by a unitary since in each full matrix summand the ordinary trace of a minimal projection gives the multiplicity in the ambient representation. Equivalently, choose matching orthonormal bases in the ranges of one minimal projection per summand and transport them by the corresponding matrix units.

Finally write $p:\mathbb F_2^I\to V\oplus V^*$ for the column map with $p(e_a)=(a,q_a)$, indexing by grades. Then
$$\ker p=D,\qquad p(e_a+e_b+e_{a+b})=(0,A(a,b,-))$$
by the multiplication rule for the operators. If the third radical is zero, the contractions span $V^*$ by annihilators, so the map is onto. The matrix $B$ is the pullback of the nondegenerate form
$$\langle (a,\xi),(b,\eta)\rangle= \xi(b)+\eta(a)$$
on $V\oplus V^*$. Thus $B$ has rank $2n$ and $D=\ker B$. A matching matrix forces the same rank on the second side, so its column map is also onto and its relation space is again the kernel. This proves the last assertion.
\end{proof}

The bijection used to test graph isomorphism need not itself preserve $D$ when there are repeated rows. There is nevertheless a useful extension.

\begin{samepage}
\begin{corollary}
Let $\Gamma,\Gamma'$ be the commutation graphs and put $R=\operatorname{rad}A$. If $C(R,V)=0$ on one side, then
$$\Gamma\simeq\Gamma'\quad\Longrightarrow\quad U\mathcal P U^*=\mathcal P'$$
for some unitary $U$. The unitary need not implement the chosen graph isomorphism.
\end{corollary}
\end{samepage}

\begin{proof}
On either side put $K=\{a:C(a,V)=0\}$. Polarizing in the second variable shows that $K\subset R$, so $K$ is a subspace. The reduction to a quotient rests on the identity
$$C(a,-)=C(b,-)\quad\Longleftrightarrow\quad a+b\in K$$
for all $a,b$. Indeed, equality gives $C(a+b,x)=A(a,b,x)$, linear in $x$. Polarizing yields $a+b\in R$, whence $A(a,b,x)=0$. The converse follows by expansion.

Collapsing equal rows therefore gives the commutation graph on $V/K$. This is the graph of the cubic restricted to any complement of $K$, with third radical $R/K$. On the first side the collapsed matrix has maximal possible binary rank $2\dim(V/K)$ by Theorem~\ref{unordered-lines}. The matching collapsed matrix has the same rank, so the theorem gives a unitary between the $2$ sets of quotient lines.

In adapted coordinates $P(u+k)=P(u)+P(k)$ with $P|_K$ linear. Removing this linear part preserves projective equivalence. The left operators then have lines represented by $L_u\otimes X_k$, since the displayed cubic factor uses only the complementary coordinates. Changing to adapted coordinates introduces at most the section correction already discussed in Section 3. Equal row multiplicities give equal dimensions of $K$ on both sides. Tensoring the quotient unitary with the unitary induced by a linear identification of these $2$ spaces proves the assertion.
\end{proof}

Even when the third radical vanishes, a matching of lines need not be linear. On $\mathbb F_2^3$ take $P$ to be the indicator of the nonzero vectors. Its third polar is the volume and its commutation graph is the complete graph on the $7$ nonzero labels together with the isolated unit. Every permutation of the $7$ lines is therefore realized by a unitary, including a transposition. For the zero cubic on the same space all lines commute, but a transposition of $2$ nonzero labels fails to preserve $D$, since it fails to preserve addition. This illustrates the role of the relation space in testing a given matching. The theorem compares sets of lines. Their spans can admit more symmetries.

The binary commutator and phase identities used here are checked in dimensions at most $3$ by \texttt{check\_operators.py}.

Without the binary labels, even associativity can disappear from the commutation graph. Take a binary space $U$ of dimension $m$ and a normalized cubic $F$ on it. On $V=U\oplus U^*$ put
$$P_F(x,z)=F(x)+z(x)$$
where $z$ is a linear form. The term $z(x)$ allows us to hide all the commutation signs of $F$.

\begin{samepage}
\begin{proposition}
All the $P_F$ above have isomorphic commutation graphs. The order of the group generated by their operator lines in the projective unitary group is
$$2^{2m+d},\qquad d=m-\dim\operatorname{rad} A_F$$
where $A_F$ is the third polar of $F$.
\end{proposition}
\end{samepage}

\begin{proof}
Choose the linear forms $q_x$ for $F$ as in Section 3. The second polar of $P_F$ is
$$C_F(x,y)+z(y)+w(x)=(z+q_x)(y)+(w+q_y)(x)$$
on the pair $(x,z),(y,w)$. Thus the involution $(x,z)\to(x,z+q_x)$ takes the graph to the one for $F=0$.

For any cubic $P$ on $V$, project the image of the column map $p$ in Theorem~\ref{unordered-lines} onto $V$. This projection is onto, with kernel $0\oplus(\operatorname{rad} A)^\perp$. Indeed the sums of $3$ columns indexed by $a,b,a+b$ give all the contractions of $A$, which span this annihilator. Modulo these contractions the column depends linearly on its index, so there is no further kernel. For $P_F$ the third radical is $(\operatorname{rad} A_F)\oplus U^*$, of codimension $d$. The image therefore has dimension $2m+d$.
\end{proof}

For $m=3$ the graphs on $64$ vertices agree up to relabeling. Write $G_F$ for the projective group generated by the lines of $P_F$. The $2$ choices
$$
\begin{array}{|c|cc|}\hline
 F&0&x_1x_2x_3\\ \hline
 d&0&3\\
 \#G_F&64&512\\ \hline
\end{array}
$$
give different group orders. Thus no matching of these graphs can carry the operator lines to one another by a unitary. In the first algebra all triples associate. In the second the basis elements indexed by the $3$ coordinate vectors of $U$ give opposite products under the $2$ bracketings.

We can tell exactly when this loss of associativity occurs. For a single sign let $R=\operatorname{rad} A$. Since $C$ is bilinear on $R\times V$, we can form
$$H=\{r\in R:C(r,R)=0\},\qquad s=\operatorname{rank}(C|_{R\times V})-\operatorname{rank}(C|_{R\times R})$$
with $s$ measuring how many independent linear forms on $V/R$ we obtain from $H$.

\begin{samepage}
\begin{theorem}
The commutation graph of a binary cubic $P$ on $V$ is isomorphic to that of a quadratic form on $V$ precisely when
$$C(H,-)=R^\perp,\qquad\text{equivalently}\qquad s=\dim(V/R)$$
where $R^\perp\subset V^*$ denotes the annihilator of $R$.
\end{theorem}
\end{samepage}

\begin{proof}
For a quadratic form the rows of the binary adjacency matrix are closed under addition. This property survives every permutation of the vertices. Put $c_a=C(a,-)$. If $c_a+c_b=c_e$, polarizing in the argument gives $A(a+b+e,-,-)=0$. Write $e=a+b+r$ with $r\in R$. The row equality now reads
$$C(r,-)=A(a,b,-)$$
so $r\in H$. Conversely, any such $r$ supplies the required row. Since the contractions span $R^\perp$, closure under addition is equivalent to $C(H,-)=R^\perp$. Restriction to $R$ maps $C(R,-)$ onto the row space of $C|_{R\times R}$ with kernel $C(H,-)$, of dimension $s$.

Suppose the rows are closed under addition and call their space $E$. Define
$$b(c_a,c_b)=C(a,b)$$
which is well defined by symmetry. Evaluation in a fixed column is linear, so $b$ is bilinear, and it is alternating. By the equal row criterion above, each row occurs $\#K$ times, where $K=\{a:C(a,V)=0\}$. Identify the vertices with $E\oplus K$ by matching each row class with its copies. The graph is now the one given by the pullback of $b$ to this space of dimension $\dim V$. A quadratic refinement is obtained by taking the coefficients above the diagonal in any basis.
\end{proof}

For a nonzero third polar we have $d=\dim(V/R)\ge3$. The criterion gives $d=s\le\dim H\le\dim R$, hence $\dim V\ge6$. Thus $64$ is the smallest possible number of vertices for this phenomenon. The program \texttt{span.py} checks the $2$ graphs and the orders of the projective groups in this example.

\section{Coefficient and multiplication algebras}

We can read the third polar directly from $C$. Equivalently, writing $B_{a,b}=L_{a+b}^{-1}L_a L_b$, we have
$$B_{a,b}L_c B_{a,b}^{-1}L_c^{-1}=(-1)^{A(a,b,c)}I$$
since $D_\xi L_c=(-1)^{\xi(c)}L_c D_\xi$. If the coordinates of the determinant belong to an algebra, how much of that algebra does the trilinear form remember?

\begin{samepage}
\begin{proposition}
Let $S$ be a nonzero finite-dimensional commutative unital algebra over $\mathbb F_2$ and let $\pi:S\to\mathbb F_2$ be linear such that the pairing $B(a,b)=\pi(ab)$ is nondegenerate. For $P(x)=\pi(x_1x_2x_3)$ on $S^3$, the third polar has zero radical. Its centroid, consisting of linear maps $T$ with
$$A(Tx,y,z)=A(x,Ty,z)=A(x,y,Tz)$$
for all $x,y,z$, is exactly the algebra of common multipliers by elements of $S$.
\end{proposition}
\end{samepage}

\begin{proof}
Expansion gives $A(x,y,z)=\pi(\det_S[x\ y\ z])$. Taking $y,z$ on the $2$ axes complementary to a given coordinate detects that coordinate by nondegeneracy. Now take $x=a e_i$ and $y=e_i$ on the same axis. The last centroid expression vanishes, so testing the first expression against every $z$ forces $T(ae_i)$ to lie on axis $i$. Write it as $T_i(a)e_i$. Testing distinct axes with coefficients $a,b,c$ gives
$$\pi\big((T_i(a)b-aT_j(b))c\big)=0\quad(c\in S)\quad\Longrightarrow\quad T_i(a)b=aT_j(b)$$
by nondegeneracy. Setting $a=b=1$ and then $b=1$ identifies all the maps with multiplication by a common element. Conversely the determinant is multilinear over $S$.
\end{proof}

For example take $S=\mathbb F_2\times\mathbb F_2$ with $\pi(a,b)=a+b$, and $S'=\mathbb F_2[t]/(t^2)$ with $\pi'(a+bt)=b$. The pairings have invertible matrices in the displayed bases. Only the second algebra has a nonzero nilpotent, ruling out a linear equivalence of the third polars. We can also compare these examples by the associative algebras generated by the left operators.

Let $D$ be a finite-dimensional unital complex algebra with an orthonormal basis whose left and right multiplications are unitary. For any $x\in D$ write $L_x(y)=xy$ and $R_x(y)=yx$. Form the unital associative algebras
$$\mathcal L=\operatorname{alg}\{L_x:x\in D\},\qquad \mathcal M=\operatorname{alg}\{L_x,R_x:x\in D\}$$
inside $\operatorname{End}(D)$. Write $N_r(D)$ for the right nucleus and $Z(D)$ for the elements commuting with all of $D$ and associating in all $3$ positions.

\begin{samepage}
\begin{lemma}
The commutants of the generated algebras are
$$\mathcal L'=\{R_a:a\in N_r(D)\},\qquad \mathcal M'=\{R_a:a\in Z(D)\}$$
and both generated algebras are closed under adjoints.
\end{lemma}
\end{samepage}

\begin{proof}
The adjoint of each unitary basis generator is its inverse, a polynomial in that generator by Cayley-Hamilton. An operator $T$ commuting with all left multiplications satisfies $Tx=T L_x1=xT1$. For $a=T1$ the remaining condition is $(xy)a=x(ya)$. Commuting also with all right multiplications gives $T=L_a$ and $(ax)y=a(xy)$. Hence $a$ commutes with every element, and
$$(xa)y=(ax)y=a(xy)=(xy)a=x(ya)=x(ay)$$
supplies the middle nucleus identity. The converse follows directly.
\end{proof}

The commutants are concrete right actions. The multiplicities of their irreducible constituents are needed to recover the concrete actions of $\mathcal L$ and $\mathcal M$.

Return to $D_P$. Write $R=\operatorname{rad} A$, $k=\dim R$, $2r=\operatorname{rank}(C|_{R\times R})$ and
$$K=\{x\in R:C(x,V)=0\},\qquad \ell=\dim K,\qquad H=\{x\in R:C(x,R)=0\}$$
where polarization makes the restriction of $C$ to $R\times V$ bilinear. The spaces $H$ and $K$ need not agree.

\begin{samepage}
\begin{theorem}
The numbers and sizes of the full complex matrix blocks are given by
$$
\begin{array}{|c|ccc|}\hline
&\text{Number}&\text{Size}&\text{Multiplicity}\\ \hline
 \mathcal L&2^{k-2r}&2^{n-k+r}&2^r\\
 \mathcal M&2^\ell&2^{n-\ell}&1\\ \hline
\end{array}
$$
where the last column gives the multiplicity of each block in the defining representation.
\end{theorem}
\end{samepage}

\begin{proof}
For $2$ fixed input grades, varying the third gives distinct output grades. The nonzero associator coefficients are twice signs. Thus no cancellation can enlarge the right nucleus beyond the span $D_R$ of the grades in $R$. Alternation gives the same nucleus in every position. The commutator test then gives $Z(D_P)=D_K$ in the same notation.

The associative algebra $D_R$ has center $D_H$. Its regular representation is closed under adjoints by the unitary basis argument, so it is semisimple. Taking coset representatives shows that $D_R$ is free over $D_H$ of rank $\#(R/H)$. Every minimal central projection therefore cuts a simple summand of dimension $2^{2r}$, hence of matrix size $2^r$. Since $\dim D_H=2^{k-2r}$, we obtain
$$D_R\simeq\bigoplus_{j=1}^{2^{k-2r}}M_{2^r}(\mathbb C)$$
with one summand per minimal central projection.

As a right module over $D_R$, the space $D_P$ is free of rank $2^{n-k}$ by the same coset argument, with the module identities supplied by nuclearity. Each simple block of the opposite algebra consequently occurs with multiplicity $2^{n-k+r}$. The finite-dimensional double commutant theorem exchanges size and multiplicity in this representation, giving the first row. For the second row use $D_K$, a commutative semisimple algebra of dimension $2^\ell$, with $D_P$ free over it of rank $2^{n-\ell}$.
\end{proof}

In particular the $2$ examples $S$ and $S'$ above both generate $M_{64}(\mathbb C)$ by left multiplication alone. In contrast, the labeled projective families distinguish even their coefficient algebras $S$ and $S'$.

\section{The trace and isometric evaluation}

Let $N=2^n$ and use the complex bilinear form $B(x,y)=N^{-1}\operatorname{Tr}L_{xy}$ on $D_P$. The trace of $L_a$ vanishes for $a\ne0$ by translation of the grades. Thus $B$ extracts the unit coefficient of $xy$, and the basis dual to $(e_b)$ is $((-1)^{P(b)}e_b)$. In particular $B$ is symmetric and nondegenerate.

\begin{samepage}
\begin{proposition}\label{trace-average}
For any pair of $B$-dual bases $(u_i),(u^i)$ the map
$$T(x)=N^{-1}\sum_i (u_i x)u^i$$
is intrinsic to the algebra and satisfies
$$T(e_a)=N^{-1}\sum_{b\in V}(-1)^{C(a,b)}e_a$$
on every homogeneous basis vector $e_a$.
\end{proposition}
\end{samepage}

\begin{proof}
The inverse bilinear form is the tensor $\sum_i u_i\otimes u^i$, independent of the choice of basis. Algebra isomorphisms intertwine the left operators and preserve their traces. For the displayed dual basis, the subspace on the grades spanned by $a,b$ is associative since the alternating third polar restricts to zero there. The term for $b$ therefore reduces to
$$(-1)^{P(b)}(e_b e_a)e_b=(-1)^{P(b)+C(a,b)}e_a e_b^2=(-1)^{C(a,b)}e_a$$
since $e_b^2=(-1)^{P(b)}e_0$. Averaging over $b$ proves the formula.
\end{proof}

For $d_a^{\rm nc}=\#\{b\in V:C(a,b)=1\}$ the sum in Proposition~\ref{trace-average} has $N-d_a^{\rm nc}$ positive terms and $d_a^{\rm nc}$ negative ones. This gives
$$T(e_a)=\left(1-\frac{2d_a^{\rm nc}}{N}\right)e_a$$
so the eigenvalue records the number of anticommuting grades. For $P=x_1x_2x_3$ the value at grade zero is one. At each nonzero grade a nonzero linear functional would give a zero average. Here $C(a,-)$ is quadratic. Indeed $P$ is supported on $v=(1,1,1)$. For $a\ne0$ the function $P(b)+P(a+b)$ equals one precisely at $v,v+a$. The eigenvalue is consequently $(-1)^{P(a)}/2$. This also illustrates the loss of labels when only the spectrum is retained.

How much multiplication can we recover from the linear span of the operators? Let $\mathcal V\subseteq\operatorname{End}(\mathcal H)$ be a linear subspace containing $I$ with $\dim\mathcal V=\dim\mathcal H=N$. Use the scalar product $\langle X,Y\rangle=N^{-1}\operatorname{Tr}(Y^*X)$, linear in the first variable. A unit vector $v$ is an admissible evaluation vector if the evaluation map $E_v(X)=Xv$ is an isometry, equivalently
$$\operatorname{Tr}(vv^*Y^*X)=N^{-1}\operatorname{Tr}(Y^*X)$$
for all $X,Y\in\mathcal V$. Since the dimensions agree, $E_v$ is then onto. We can transport the action of $X$ on $\mathcal H$ back to $\mathcal V$ by putting
$$m_v(X,Y)=E_v^{-1}(XYv),\qquad m_v(I,Y)=Y,\qquad m_v(X,I)=X$$
for $X,Y\in\mathcal V$. Replacing $v$ by a phase multiple leaves this product unchanged, so only the projection $vv^*$ matters.

\begin{samepage}
\begin{theorem}
For admissible $v,w$, the products $m_v,m_w$ are unitarily isomorphic if and only if
$$U\mathcal VU^*=\mathcal V,\qquad Uvv^*U^*=ww^*$$
for some unitary $U$ on $\mathcal H$. Thus the isomorphism classes correspond to orbits of projections under the unitary normalizer of $\mathcal V$.
\end{theorem}
\end{samepage}

\begin{proof}
Given a normalizing unitary $U$ taking $v$ to $w$ up to phase, adjust its phase so that $Uv=w$. Conjugation by $U$ then intertwines the $2$ products. Conversely let $F$ be a unitary isomorphism of the products, so $F(I)=I$. The unitary $U=E_w F E_v^{-1}$ takes $v$ to $w$. For all $X,Y\in\mathcal V$,
$$UX(Yv)=E_w F(m_v(X,Y))=F(X)F(Y)w=F(X)U(Yv)$$
and the vectors $Yv$ span $\mathcal H$, whence $UXU^{-1}=F(X)$.
\end{proof}

For example, the $L^\beta_a$ of Section 6 form an orthonormal basis of their span by disjoint translation supports. Each $e_k$ is admissible and
$$m_{e_k}(L^\beta_a,L^\beta_b)=\beta_k(a,b)L^\beta_{ab}$$
by evaluation on $e_k$. Section 6 keeps the individual lines labeled. Here we allow any unitary change of coordinates on the span.

For an admissible $v$ and $\tau(X)=N^{-1}\operatorname{Tr}X$, evaluation at $I$ yields
$$\tau(m_v(X,Y))=\langle XYv,v\rangle$$
for $X,Y\in\mathcal V$. The admissibility equations alone involve $Y^*X$. They imply the usual trace on products $XY$ when $\mathcal V$ is self-adjoint. In that case one may further require
$$\operatorname{Tr}(vv^*[XY,Z])=0,\qquad X,Y,Z\in\mathcal V$$
where the brackets denote the ordinary operator commutator. The condition is invariant under the unitary normalizer.

\begin{samepage}
\begin{proposition}
Let $\mathcal W$ be the complex span of the tests $Y^*X$, enlarged by the commutator tests when required. Suppose
$$\{D=D^*: \operatorname{rank}D\le2,\ \operatorname{Tr}(DT)=0\text{ for all }T\in\mathcal W\}=\{0\}$$
in $\operatorname{End}(\mathcal H)$. Then at most one admissible projection satisfies the specified tests.
\end{proposition}
\end{samepage}

\begin{proof}
The difference of $2$ solutions is self-adjoint of rank at most $2$ and annihilates all the tests.
\end{proof}

This sufficient condition tests equality of projections. Uniqueness of an orbit can hold when many projections solve the equations. For example take $\mathcal V$ to be the diagonal matrices on $\mathbb C^N$. The isometric vectors have all coordinates of modulus $N^{-1/2}$ and are conjugate under diagonal unitaries. The product is ordinary diagonal multiplication. More generally if $\mathcal V$ is closed under multiplication then $m_v(X,Y)=XY$ for every admissible $v$ by direct evaluation. The normalizer theorem gives transitivity in this case whenever solutions exist.

\begin{samepage}
\begin{question}\label{eval-question}
For the left span $\mathcal V$ of a binary cubic with $\operatorname{rad}A=0$, let $\mathcal E$ consist of the admissible projections satisfying the extra commutator tests. What intrinsic conditions on $\mathcal V$ give
$$\mathcal E=\{UPU^*:U\text{ unitary},\ U\mathcal VU^*=\mathcal V\}$$
for some $P\in\mathcal E$, in every dimension?
\end{question}
\end{samepage}

The block result in Section 8 determines the associative envelope for this question. It does not determine the span or its normalizer.

What can we read from the span before choosing any evaluation vector? For the binary cubic $P$ put
$$\mathcal V=\operatorname{span}_{\mathbb C}\{L_x:x\in V\}\subset M_N(\mathbb C),\qquad \Pi:M_N(\mathbb C)\to\mathcal V$$
where $\Pi$ is orthogonal projection for the normalized trace scalar product. We have $2$ natural products on the same inputs $X,Y\in\mathcal V$, namely
$$m(X\otimes Y)=XY,\qquad M(X\otimes Y)=\Pi(XY)$$
taking values in $M_N(\mathbb C)$ and $\mathcal V$ respectively. Both use ordinary matrix multiplication. In particular $M$ can vanish on a pair of unitary matrices.

For $x\in V$ let $R_x$ be the radical of the bilinear form obtained by fixing $x$ in the associator. Write
$$R_x=\{y:A(x,y,-)=0\},\qquad q(x)=\#R_x=N2^{-\operatorname{rank} A(x,-,-)}$$
so $q(x)$ counts the grades which associate with $x$ and every third grade.

\begin{samepage}
\begin{theorem}[Ranks from the left span]\label{span-ranks}
Put $D=MM^*$ on $\mathcal V$ and $Q=mm^*$ on $M_N(\mathbb C)$. We have
$$M(L_x\otimes L_y)=\begin{cases}
(-1)^{q_x(y)}L_{x+y}&y\in R_x\\
0&y\notin R_x
\end{cases}$$
and the spectral formulas
$$D L_x=q(x)L_x,\qquad Q(L_xL_y)=q(x+y)L_xL_y$$
for all $x,y$. In particular the span up to unitary conjugacy determines the distribution of the ranks of $A(x,-,-)$.
\end{theorem}
\end{samepage}

\begin{proof}
For a fixed output shift $t=x+y$, Section 7 gives
$$L_xL_{t+x}=(-1)^{q_x(t+x)}L_t D_{A(t,x,-)}$$
where $D_\xi$ multiplies the vector of grade $a$ by $(-1)^{\xi(a)}$. Distinct shifts have disjoint matrix supports. At a given shift the matrices $L_t D_\xi$ form an orthonormal family by character orthogonality. Projection to $\mathcal V$ keeps just $\xi=0$, proving the first formula.

As $x$ varies, each character in the image of $x\to A(t,x,-)$ occurs $q(t)$ times. Thus the columns of $m$ in the orthonormal basis $L_x\otimes L_y$ are signed members of an orthonormal family, each repeated $q(t)$ times at shift $t$. Summing their rank one projections gives the formula for $Q$. Keeping just the columns with trivial character gives the formula for $D$.
\end{proof}

The spectrum lists the ranks with multiplicities. Which ranks occur together at $x,y,x+y$? We can test such incidences by using the products once more. Put
$$u(x)=\sum_{y\in V}q(y)q(x+y),\qquad I(A)=\sum_{x\in V}\sum_{y\in R_x}q(x)u(y)u(x+y)$$
so that the first sum is ordinary convolution on the group of grades. How can we perform it after forgetting the grades?

\begin{samepage}
\begin{proposition}\label{span-sum}
With the ordinary, unnormalized partial trace over the second copy of $\mathcal V$, put
$$U=\operatorname{Tr}_2\big[(m^*Qm)(I\otimes D)\big]$$
on the first copy. Then
$$U L_x=u(x)L_x,\qquad I(A)=\operatorname{Tr}\big[U M(D\otimes U)M^*\big]$$
where the last trace is the ordinary trace on $\mathcal V$.
\end{proposition}
\end{samepage}

\begin{proof}
In the partial trace fix the second input $L_y$. Different first indices give different shifts after multiplication, so the off-diagonal entries vanish. The contribution at $L_x$ is
$$q(y)\langle Q(L_xL_y),L_xL_y\rangle=q(y)q(x+y)$$
by Theorem~\ref{span-ranks}. Summing gives $u(x)$. By cyclicity the last trace can be taken on $\mathcal V\otimes\mathcal V$ with operator $(D\otimes U)M^*UM$. Its diagonal at $L_x\otimes L_y$ vanishes for $y\notin R_x$ and is $q(x)u(y)u(x+y)$ otherwise, since the sign occurs twice.
\end{proof}

Here is a geometric interpretation of this trace. Triangulate a sphere, allowing parallel edges, and label its vertices by grades. Give a triangle with labels $a,b,c$ the sign $(-1)^{A(a,b,c)}$. Sum the product of the signs over all labelings with one vertex fixed at $0$. The choice of this vertex is immaterial. Indeed translating all labels by $t$ adds the terms $A(t,a,b)$ from the edges to the total exponent, each twice.

Start with a tetrahedron. To decorate an edge with endpoints $a,b$, double the edge, put a vertex $c$ inside the digon and join it to both endpoints. Subdivide one of the $2$ triangles by joining a new vertex $d$ to its $3$ corners. The exponent on these $4$ triangles is
$$A(a,b,c)+A(a,b,d)+A(b,c,d)+A(c,a,d)=A(a+b,a+c,a+d)$$
so summing over $c,d$ gives $Nq(a+b)$. For a second decoration double the edge and join $c$ to both ends as before. Apply the first decoration to both new edges $ac,bc$. The original $2$ triangle signs cancel, so the $10$ added triangles contribute
$$N^2\sum_c q(a+c)q(b+c)=N^2u(a+b)$$
after summing over the interior.

Label the tetrahedron $0,x,y,z$. Use the first decoration on $0x$ and the second on both $0y$ and $xy$. The exponent on the original tetrahedron is $A(x,y,z)$, so summation over $z$ gives $N$ for $y\in R_x$ and zero otherwise. The sum for this sphere, whose dual graph has $4+4+10+10=28$ vertices, is therefore
$$N^6\sum_{x\in V}\sum_{y\in R_x}q(x)u(y)u(x+y)=N^6 I(A)$$
which Proposition~\ref{span-sum} recovers from the span without the addition of the labels. The program \texttt{span.py} compares the trace with the grade sum in dimensions $3,5,6$.

\section{Fourier analysis on octonion products}

In the description of Albuquerque and Majid \cite{AM}, the octonions arise by twisting the group algebra of $\mathbb F_2^3$. We apply the central splitting of Theorem~\ref{split} to the signed octonion loop. Let $P_o$ be one on the $7$ nonzero vectors of $\mathbb F_2^3$ and zero at the origin. Its square-free expansion is the sum of the $7$ nonconstant monomials. Thus $A_o(a,b,c)=\det[a\ b\ c]$. The odd sign algebra with basis $e_a$ and product $e_ae_b=(-1)^{q_a(b)}e_{a+b}$ is the octonion algebra over $\mathbb R$ before complexification.

Here is a direct identification. Use quaternion units $h_x=i^{x_1}j^{x_2}$ for $x\in\mathbb F_2^2$, and double via
$$(p,q)(r,t)=(pr-\bar t q,tp+q\bar r)$$
for quaternion entries $p,q,r,t$. On the basis $(h_x,0),(0,h_x)$ with labels $(x,0),(x,1)$, substitution gives multiplication exponent
$$x_1y_1+x_2y_2+x_2y_1+s(x_1y_2+x_2y_1)        +r(y_1+y_2+y_1y_2)+rs$$
for inputs $(x,r),(y,s)$. Its diagonal is $P_o$, its commutator is the second polar of $P_o$, and its coboundary on the third input $(z,t)$ is $t\det(x,y)+s\det(x,z)+r\det(y,z)$. The splitting argument of Lemma~\ref{gauge} identifies this table with our table by signs. An alternative field presentation is given by Basak~\cite{Basak}.

Write $O_{16}$ for the signed basis loop. The $7$ nonzero grades are the points of the Fano plane. Each line consists of $a,b,a+b$ for $a,b$ distinct and nonzero. Its $3$ pairs of units, together with $\pm1$, form a quaternion group. Thus $3$ distinct points give a change of sign precisely when they do not lie on a common line.

There are $7\cdot6\cdot4=168$ independent ordered triples of grades among $8^3$. For independent uniform units the probability of associating is therefore
$$P\big((xy)z=x(yz)\big)=1-\frac{7\cdot6\cdot4}{8^3}=\frac{43}{64}$$
because the sign changes exactly on the independent triples of grades. Every homomorphism into a group identifies the $2$ bracketings of each triple, so it kills the sign of an independent triple. Such a map factors through the elementary abelian quotient. This is the obstruction to a faithful group representation of the loop.

The octonion table gives a concrete test of the reconstruction results. Change the product of units of grades $a,b$ to
$$x\circ y=(-1)^{a_1b_1}xy$$
where $a_1,b_1$ are their first coordinates. The extra exponent is bilinear, so its coboundary is zero. The change of brackets is still governed by the determinant, and the same cancellation of the $2$ changes of brackets as in Section 3 gives the Moufang identity. The square exponent is now $P_o(a)+a_1$. Thus the elements of order $2$ are $-1$ and the $8$ units with $a_1=1$, whereas the old table has just one such element.

Here we can see directly why the left multiplication groups coincide. Let $D$ multiply a unit of grade $c$ by $(-1)^{c_1}$. Choose units $u,v$ in the second and third coordinate directions. With either table the determinant rule gives
$$L_{uv}^{-1}L_uL_v=D$$
where each translation and the product $uv$ are taken in that table. Hence $D$ belongs to both groups. The new translation by $x$ is $L_xD^{a_1}$ in terms of the old one. Since $D^2=1$, the $2$ groups are equal as permutation groups. Inversion, on the other hand, exchanges the $2$ units over each grade with $a_1=1$ for the old table and fixes them for the new one.

Denote the corresponding left operators on the odd sectors by $T_a,T'_a$, using the same representatives. The diagonal unitary $Ue_b=\mathrm i^{b_1}e_b$ satisfies
$$UT_a=\mathrm i^{a_1}T'_aU$$
since the integer representative of the first coordinate of $a+b$ is $a_1+b_1-2a_1b_1$. The program \texttt{octonion\_pair.py} checks both tables.

We next take a central product, identifying the signs in several copies of $O_{16}$. The construction of code loops by centrally twisted products is treated by Hsu \cite{HsuC}. For $d\ge1$ take $V=(\mathbb F_2^3)^d$, $N=8^d$, $P_d(a)=\sum_i P_o(a_i)$ and $L_d=L_{P_d}$. The odd algebra is $A_d=(\mathbb O\otimes_{\mathbb R}\mathbb C)^{\otimes d}$ in the tensor basis. In particular one uses the tensor Hilbert norm. For $d\ge2$ take a basis unit $e$ with $e^2=-1$. We have
$$(1+e\otimes e)(1-e\otimes e)=1-e^2\otimes e^2=0$$
in the first $2$ factors, so the norm cannot be multiplicative. Put
$$s_a=\frac{f(0,a)+f(1,a)}{\sqrt2},\quad  b_a=\frac{f(0,a)-f(1,a)}{\sqrt2},\quad  \alpha_\ell=\frac1{\sqrt N}\sum_a(-1)^{\ell(a)}s_a,\quad  B_f=\sum_a b_a e_a$$
so that $\mathcal F_d f=(\alpha,B_f)$ defines a unitary transform. To invert, apply the inverse Walsh matrix to $\alpha$ and take $f(t,a)=(s_a+(-1)^t b_a)/\sqrt2$. In these coordinates
$$\mathcal F_d(f*g)=  \big(\sqrt{2N}\,\alpha(f)\alpha(g),\ \sqrt2\,B_f B_g\big)$$
where $\alpha(f)\alpha(g)$ is the pointwise product. The trivial sector of Theorem~\ref{split} has ordinary additive convolution, and the normalized Walsh matrix gives the extra factor $\sqrt N$ there. The unit maps to $((2N)^{-1/2}\mathbf1,2^{-1/2}1)$ and the odd part of the convolution associator is $2((B_f B_g)B_h-B_f(B_g B_h))$.

We use the normalization fixed in Section 1.

\begin{samepage}
\begin{proposition}[Central descent]\label{fd:descent} Let $\pi:O_{16}^d\to L_d$ add the $d$ signs and retain all grades. Its kernel consists of lists of signs with sum zero and has size $k=2^{d-1}$. Define $J\delta_a=k^{-1/2}\sum_{\pi(x)=a}\delta_x$. Let $J_{\rm out}$ place the $2$ output sectors in the all-even and all-odd sectors of the tensor product, respectively. Then
$$\mathcal F_1^{\otimes d}J=J_{\rm out}\mathcal F_d,\qquad  (Jf)*(Jg)=\sqrt k\,J(f*g)$$
for all functions $f,g$ on $L_d$.
\end{proposition}
\end{samepage}

\begin{proof} The defining cochain is a sum of block cochains, so $\pi$ is a surjective loop homomorphism. The normalized sum on a fiber is isometric. Taking Fourier transforms in the $d$ signs gives zero except on characters trivial on the kernel. Testing sign vectors with $2$ nonzero positions shows that all character bits must coincide. On a fiber of total sign $s$, the character with constant bit $c$ contributes
$$\frac1{\sqrt{2^dk}}\sum_{t_1+\ldots+t_d=s}(-1)^{c(t_1+\ldots+t_d)}=\frac{\sqrt k}{\sqrt{2^d}}(-1)^{cs}=\frac{(-1)^{cs}}{\sqrt 2}$$
for $c=0,1$. Only the even branch is further transformed by Walsh. For the product, each point in the output fiber has $k$ factorizations using one element from each prescribed input fiber, by unique division. The $2$ normalizing factors cancel this count.
\end{proof}

Proposition~\ref{fd:descent} identifies the $2$ surviving sectors. On basis inputs the isometry $\mathcal F_d$ is implemented by a Hadamard on the central bit followed by $3d$ Hadamards on the grades controlled on central value zero. For the usual one-qubit gates $S=\operatorname{diag}(1,i)$, $T=\operatorname{diag}(1,e^{i\pi/4})$, $X$ the bit flip and $H$ the normalized Hadamard, direct multiplication gives $(SHT)X(SHT)^*=H$. Conjugate each controlled $X$ accordingly and surround the controlled layer by $X$ on the central bit. This uses $3d$ controlled $X$ and $6d$ gates $T^{\pm1}$ without ancillas. This gate count starts with the labeled central coordinates and excludes the cost of preparing the input.

How can we find the individual octonion factors if we have forgotten the tensor coordinates? We can do this even if some units in different factors anticommute. Let $G$ be a simple graph on $\{1,\ldots,d\}$ and choose a nonzero linear form $\ell$ on $\mathbb F_2^3$. For $x,y\in V$ change the multiplication to
$$e_x\circ e_y=(-1)^{f_G(x,y)}e_xe_y,\qquad f_G(x,y)=\sum_{\substack{i<j\\ij\in E(G)}}\ell(x_i)\ell(y_j)$$
where $e_xe_y$ is the product in $A_d$. The extra sign is bilinear in the exponent. Thus the cubic becomes $P_d(x)+f_G(x,x)$ and the associator is still
$$A(x,y,z)=\sum_i\det[x_i\ y_i\ z_i]$$
by cancellation in the change of brackets. Write $L_x$ for the new left operators and $\mathcal V_G$ for their span. This choice of factor gives the operators of Section 7 up to a change of basis and individual signs by Lemma~\ref{gauge}.

\begin{samepage}
\begin{theorem}[Recovering the factors]\label{block-recovery}
The subspace $\mathcal V_G\subset M_{8^d}(\mathbb C)$ determines the unordered family
$$W_i=\operatorname{span}\{L_x:x_i\ne0,\ x_j=0\text{ for }j\ne i\},\qquad 1\le i\le d$$
and the edges of $G$. In particular, for graphs $G,G'$ on $d$ vertices,
$$U\mathcal V_G U^*=\mathcal V_{G'}\ \text{for some unitary }U\qquad\Longleftrightarrow\qquad G\simeq G'$$
without any marking of the individual operator lines or the unit vector.
\end{theorem}
\end{samepage}

\begin{proof}
With $N=8^d$, the size of $R_x$ is $N4^{-j}$ for $x$ supported in $j$ positions. Indeed in each nonzero position $y_i$ must be $0$ or $x_i$, and elsewhere it is arbitrary. Thus Theorem~\ref{span-ranks} gives
$$W=\ker(D-(N/4)I)=\bigoplus_i W_i$$
directly from the span. For $X\in W$ consider the map on $W$ given by
$$B_X(Y)=M(X\otimes Y)-\tau(XY)I,\qquad \tau=N^{-1}\operatorname{Tr}$$
where the scalar term removes the contribution of equal grades.

On $W_i\otimes W_i$ the resulting bilinear map vanishes. Indeed distinct nonzero grades there have a nontrivial contraction, so their product projects to zero. On $W_i\otimes W_j$ for $i\ne j$ it sends the $49$ basis pairs to distinct orthonormal vectors up to signs, supported on $\{i,j\}$. In the reverse order each pair gives the same vector up to sign. Different unordered pairs of positions give orthogonal outputs.

Write $X=\sum_i X_i$ and $Y=\sum_i Y_i$. If $X$ has just one nonzero component $X_i$, the preceding calculation gives $\ker B_X=W_i$. Suppose $X_i$ and $X_j$ are both nonzero. Denote the coefficients of $X_i,Y_i$ at a nonzero local grade $a$ by $x_{ia},y_{ia}$. Vanishing on the output pair $\{i,j\}$ gives
$$x_{ia}y_{jb}+\varepsilon_{ab}y_{ia}x_{jb}=0,\qquad \varepsilon_{ab}\in\{1,-1\}$$
at every pair $a,b$ of nonzero local grades. Fix $b$ with $x_{jb}\ne0$. All of $Y_i$ is determined by the single scalar $y_{jb}$. Fixing $a$ with $x_{ia}\ne0$ and using each pair $\{i,k\}$ now determines every $Y_k$ with $k\ne i$. Thus $\dim\ker B_X\le1$ in this case. We obtain the intrinsic description
$$\{W_1,\ldots,W_d\}=\{\ker B_X:0\ne X\in W,\ \dim\ker B_X=7\}$$
valid also for $d=1$.

Two distinct spaces commute element by element precisely when their vertices are not joined. In fact the commutation sign between the local grades $a,b$ is $1$ off an edge and $(-1)^{\ell(a)\ell(b)}$ on an edge. On each edge there are grades with both values of $\ell$ equal to $1$. Thus conjugation of the spans gives a graph isomorphism.

Conversely, permuting the blocks by a graph isomorphism preserves the cubic, since the diagonal of $f_G$ is independent of the order of the endpoints. Lemma~\ref{gauge} gives an isomorphism by a signed permutation of the basis on the odd sector. The corresponding unitary conjugates the left spans.
\end{proof}

For example, on $2$ vertices the $2$ graphs give the same eigenvalues $64,16,4$ of $D$ with multiplicities $1,14,49$. In both cases we recover $2$ spaces of dimension $7$ inside the middle eigenspace. Whether they commute distinguishes the graphs. The program \texttt{span.py} tests the kernel calculation for $2$ factors.

Which vectors can play the role of the unit? On $A_d$ we keep only the space $\mathcal V$ of left multiplications. We return to Question~\ref{eval-question} for the untwisted product. The third polar has zero radical since we can test each determinant separately.

On one copy of $\mathbb O$ write $\gamma_1,\ldots,\gamma_7$ for left multiplication by the imaginary basis units in any fixed order. The square and commutator formulas of Section 7 give
$$\gamma_i^t=-\gamma_i,\qquad \gamma_i\gamma_j+\gamma_j\gamma_i=-2\delta_{ij}I,\qquad \mathcal V=\operatorname{span}_{\mathbb C}(I,\gamma_1,\ldots,\gamma_7)^{\otimes d}$$
where the transpose formula follows from orthogonality. Products of distinct generators in increasing order and of lengths $0,1,2,3$ give an orthogonal basis of $M_8(\mathbb C)$ for the trace scalar product. Indeed for distinct words $X,Y$ the product $X^*Y$ reduces up to sign to a word of length between $1$ and $6$. Conjugate by a generator inside the word for even length and outside for odd length. This negates the word, giving trace zero. Transposition now gives the decomposition
$$
\begin{array}{|c|c|c|}\hline
&\text{Lengths}&\text{Dimension}\\ \hline
\text{Symmetric}&0,3&1+35=36\\
\text{Skew-symmetric}&1,2&7+21=28\\ \hline
\end{array}
$$
since reversing a word of length $r$ and negating its letters contributes $(-1)^{r(r+1)/2}$.

\begin{samepage}
\begin{theorem}[Evaluation on octonion products]
The admissible projections satisfying the commutator tests are exactly
$$\mathcal E=\{v_1v_1^t\otimes\ldots\otimes v_dv_d^t:v_i\in S^7\}\simeq(\mathbb{RP}^7)^d$$
where $S^7$ is the real unit sphere in $\mathbb O$.
\end{theorem}
\end{samepage}

\begin{proof}
The commutators $[XY,Z]$ with $X,Y,Z\in\mathcal V$ span exactly the space generated by the basis tensors having at least one skew-symmetric factor. Indeed take elementary tensors of generators and identities. In each position the local product $XY$ commutes or anticommutes with the local $Z$. Anticommutation gives an output of length $1$ or $2$, and a nonzero commutator requires an odd number of such positions.

Conversely choose one skew-symmetric factor of a prescribed tensor. In this position use one of the formulas
$$[\gamma_i,\gamma_j]=2\gamma_i\gamma_j,\qquad [\gamma_i\gamma_j,\gamma_j]=-2\gamma_i\qquad (i\ne j)$$
with $Y=I$ locally in the first case. Elsewhere realize lengths at most $2$ with $Z=I$, and length $3$ by taking $\gamma_i\gamma_j$ and $\gamma_k$ with $3$ distinct indices. These commute, so the global commutator is twice the prescribed tensor up to sign.

Thus $vv^*$ passes the commutator tests precisely when it is a linear combination of tensors of symmetric matrices, or equivalently is fixed by transposition in each position separately. Write $v=\sum_i e_i\otimes w_i$ using the real basis of the first factor. Transposing there gives
$$w_iw_j^*=w_jw_i^*\qquad\text{for all }i,j$$
so all $w_i$ are real multiples of any nonzero $w_j$, by comparing ranges and then coefficients. This splits off a real unit vector. Repeating the argument gives the asserted product up to an overall phase. Finally the tests $Y^*X$ are spanned by tensors of identities and skew-symmetric matrices. On each real unit vector a skew-symmetric matrix has expectation zero, equal to its normalized trace. Taking products proves admissibility.
\end{proof}

Already for $d=2$ the isometry tests alone allow more vectors. Take orthogonal real unit vectors $u,w$ and put
$$v=\frac{u\otimes u+\mathrm i w\otimes w}{\sqrt2},\qquad K=wu^t-uw^t,\qquad S=wu^t+uw^t$$
so that $v$ passes every test $Y^*X$. Indeed the cross terms vanish by orthogonality for a single skew-symmetric factor and cancel by the phase $\mathrm i$ for $2$ real skew-symmetric factors. Yet $(K\otimes S)v=-\mathrm i v$, and $K\otimes S$ belongs to the commutator span. The program \texttt{span.py} exhibits a single commutator detecting this vector for $u=1$ and $w$ a basis unit.

Let $\mathcal N$ be the unitary normalizer of $\mathcal V$ modulo scalar unitaries, and let $G_2$ denote the real automorphism group of $\mathbb O$. Write $p$ for the orthogonal projection onto the line of $1^{\otimes d}$. At $d=1$ the classical action of $\operatorname{Spin}(7)$ on $S^7$ with stabilizer $G_2$ induces the transitive action of $SO(7)$ on $\mathbb{RP}^7$, see Baez \cite{Baez}.

\begin{samepage}
\begin{theorem}[Symmetries of the left span]
We have
$$\mathcal N\simeq SO(7)^d\rtimes S_d,\qquad \mathcal E=\mathcal N\cdot p,\qquad \operatorname{Stab}_{\mathcal N}(p)\simeq G_2^d\rtimes S_d$$
where $S_d$ permutes the factors. Thus every evaluation in $\mathcal E$ recovers $A_d$ up to unitary isomorphism.
\end{theorem}
\end{samepage}

\begin{proof}
By Theorem~\ref{block-recovery} for the empty graph, each normalizing unitary permutes the spaces $W_i$. All permutations occur by permuting the tensor factors. After undoing this permutation, conjugation acts on the skew-adjoint part of each $W_i$ by a real orthogonal matrix, since the $\gamma_j$ form an orthonormal basis there for the normalized trace scalar product. A unitary acting trivially on every $W_i$ is scalar, since the generators in each position generate the full local matrix algebra.

For orthogonal imaginary unit vectors $x,y$ write $\gamma_x,\gamma_y$ for their left multiplications. Since they anticommute and square to $-I$, conjugation by
$$U(t)=\exp(t\gamma_x\gamma_y)=\cos t\,I+\sin t\,\gamma_x\gamma_y$$
rotates $\gamma_x,\gamma_y$ through $2t$ and fixes the perpendicular generators. These rotations generate $SO(7)$. A reflection negating just $\gamma_1$ is impossible since $\gamma_1\ldots\gamma_7$ commutes with every generator and hence is a nonzero scalar. It would negate this scalar. Any orientation reversing action in that position could be reduced to this reflection by a rotation, so every local action lies in $SO(7)$.

In one factor every real unit vector has the form $\cos t\,1+\sin t\,z$ with $z$ an imaginary unit vector. Choose an imaginary unit vector $x$ perpendicular to $z$ and put $y=-xz$. Orthogonality of $\gamma_x$ gives $y\perp 1,x$ and $\|y\|=1$, while $\gamma_x^2=-I$ gives $xy=z$. Thus $U(t)1$ is the prescribed vector. Independent rotations reach every element of $\mathcal E$, which is invariant under the normalizer.

An element fixing $p$ is, up to permutation and phase, a tensor product of local normalizers, each preserving the unit line. In each factor choose the phase so that $U1=1$. The operator $UL_aU^*$ belongs to the left span and takes $1$ to $Ua$, so it equals $L_{Ua}$. Thus $U$ is multiplicative. It acts on the imaginary octonions by the real rotation of the generators. Conversely a real automorphism preserves the imaginary space and its norm, since for real $s$ and imaginary $x$ we have $(s1+x)^2=(s^2-\|x\|^2)1+2sx$. It therefore extends to a unitary normalizer fixing $1$. This proves the stabilizer formula, and the evaluation theorem of Section 9 identifies all the products with evaluation at the unit.
\end{proof}

\section{Support and multiplication channels}

Let $m$ denote the product on $A_d$ and $N=8^d$. Write $F_j$ for the space with imaginary factors in exactly $j$ positions and scalar factors elsewhere. Put $m_L(x,y,z)=(xy)z$, $m_R(x,y,z)=x(yz)$, and $\mathcal A=m_L-m_R$. To distinguish the spaces $F_j$ by multiplication alone, we compute
$$m_Lm_R^*|_{F_j}=N^2 4^{-j} I,\qquad  \mathcal A\mathcal A^*|_{F_j}=2N^2(1-4^{-j})I$$
on the support space $F_j$. Indeed each bracketing sends a homogeneous triple to the sum of its degrees. Thus the overlap at output $u$ is diagonal and equals
$$\prod_{\ell=1}^d  \sum_{a,b\in\mathbb F_2^3}(-1)^{\det[a\ b\ u_\ell]}$$
where a zero output component contributes $64$. For a nonzero component, summing first in $b$ leaves only $a=0,u_\ell$, giving $16$. Counting gives $m_Lm_L^*=m_Rm_R^*=N^2 I$. This proves both formulas, including $\dim F_j=\binom dj7^j$. Interpolation at the distinct eigenvalues recovers the projections from ordered multiplication and its adjoint alone. For one octonion factor the invariant tensors are described by the $G_2$ diagrams of Kuperberg \cite{Kup}. With several factors we also have to account for permutations of the supports.

\begin{samepage}
\begin{theorem}[Multiplication channels] Let $G_d=G_2^d\rtimes S_d$, where $G_2$ acts by real automorphisms of $\mathbb O$. The $F_j$ are pairwise inequivalent irreducible complex $G_d$-modules. An orthogonal basis for $\operatorname{Hom}_{G_d}(F_i\otimes F_j,F_k)$ consists of maps $C_\nu$ indexed by integers $\nu\geq0$ for which
$$a=\frac12(i+j-k-\nu),\quad b=\frac12(i+k-j-\nu),\quad  c=\frac12(j+k-i-\nu),\quad z=d-a-b-c-\nu$$
are integers satisfying $a,b,c,z\geq0$. In this basis the multiplication projected to $F_k$ and the Hilbert-Schmidt norms are
$$\left.\operatorname{pr}_k m\right|_{F_i\otimes F_j}  =\sum_\nu(-1)^a C_\nu,\qquad  \|C_\nu\|_{\rm HS}^2=\frac{d!}{z!a!b!c!\nu!}\,7^{a+b+c}42^\nu$$
where the sum ranges over the admissible values of $\nu$.
\end{theorem}
\end{samepage}

\begin{proof} The imaginary module $W$ has no invariant vectors and is irreducible. Indeed the diagonal sign characters of $\mathbb F_2^3$ act by $7$ distinct nontrivial weights. Every invertible binary change of coordinates lifts to a signed automorphism, since it preserves $P_o$ and hence all $3$ polars, and the difference cocycle splits. These lifts act transitively on the $7$ lines. Any invariant subspace is a sum of weight lines, proving the claim. The unit and imaginary parts are invariant under real automorphisms because a nonzero imaginary vector is characterized by having a negative scalar square. Such automorphisms also preserve its real norm.

There is one invariant bilinear form on $W$ up to scalar, the complex bilinear extension of the dot product. There is one equivariant map $W\otimes W\to W$ up to scalar. The sign characters force its value on $e_x,e_y$ into the line $e_{x+y}$ when $x\ne y$ and force zero when $x=y$. The imaginary part of multiplication, denoted $x\times y$, realizes this rule with nonzero coefficients for each distinct pair. Ratios to its coefficients are constant by transitivity of binary changes on ordered independent pairs.

For the product group $G_2^d$, each fixed support gives an irreducible tensor product, and different supports give inequivalent modules. This also follows by applying the sign characters and signed changes independently at each position. Permutations act transitively on the supports of fixed size, proving the assertion for $G_d$. Write a local factor as $s+x$ with $s$ scalar and $x$ imaginary. The formula
$$(s+x)(t+y)=(st-x\cdot y)+(sy+tx+x\times y)$$
gives the $5$ allowed support triples $000,110,011,101,111$, in the order of the terms. The local maps are multiplication of scalars, the dot product, the $2$ scalar actions and the cross product. For fixed global supports the maps tensor independently, as is seen by projecting to invariants one factor at a time. Permutations of positions act on this basis without signs. Summing over each orbit gives $C_\nu$. With the patterns now ordered as $000,110,101,011,111$, the respective counts $z,a,b,c,\nu$ satisfy
$$i=a+b+\nu,\qquad j=a+c+\nu,\qquad k=b+c+\nu,\qquad d=z+a+b+c+\nu$$
which give the stated parameters. Distinct support triples are orthogonal as operator blocks. The local squared norms are $1,7,7,7,42$, the last from the $7\cdot6$ ordered distinct imaginary inputs. The multinomial factor counts arrangements. Only pattern $110$ contributes a minus sign in multiplication, proving the formula.
\end{proof}

For example at $d=3$ and $i=j=k=2$ the values $\nu=0,2$ give
$$\operatorname{pr}_2m|_{F_2\otimes F_2}=-C_0+C_2$$
since $a=1$ for $\nu=0$ and $a=0$ for $\nu=2$. A support measurement alone cannot distinguish their contributions.

Can we separate the channels by multiplying once more? The idea is to insert the same imaginary unit between the $2$ inputs, multiplying the first on the right and the second on the left. Evaluating the operator spaces $W_r$ of Section 10 at the unit identifies them with the summands of $F_1=\bigoplus_{r=1}^d W_r$, with the imaginary factor in position $r$. Let $\mathcal B_r$ consist of the $7$ imaginary basis units there and put $\mathcal B=\bigcup_r\mathcal B_r$. On $F_i\otimes F_j$ consider
$$T_{ij}(x\otimes y)=\sum_{e\in\mathcal B}\operatorname{pr}_i(xe)\otimes\operatorname{pr}_j(ey)$$
so that we keep the original support sizes on both sides.

The sum is intrinsic. Indeed the unit is the unique nonzero idempotent in $F_0$ and
$$\sum_{e\in\mathcal B}e\otimes e=-(\operatorname{pr}_1\otimes\operatorname{pr}_1)m^*1$$
since the scalar part of the product on $F_1$ is minus the dot product. We insert this tensor between $x$ and $y$ and multiply adjacent pairs. In particular we never have to exchange the order of the inputs.

\begin{samepage}
\begin{theorem}[Separating the channels]
Fix $i,j,k$ and put $M=\operatorname{pr}_k m|_{F_i\otimes F_j}$. For each admissible $\nu$ we have
$$C_\nu T_{ij}=\lambda_\nu C_\nu,\qquad \lambda_\nu=-6a+3\nu=6\nu-3(i+j-k)$$
where $a=(i+j-k-\nu)/2$. In particular
$$C_\nu=(-1)^a M\prod_{\mu\ne\nu}\frac{T_{ij}-\lambda_\mu I}{\lambda_\nu-\lambda_\mu}$$
with the product over the other admissible indices. Thus ordered multiplication, its adjoint and the unit recover each channel separately.
\end{theorem}
\end{samepage}

\begin{proof}
Take basis tensors as inputs. If $e\in\mathcal B_r$ and either input is scalar at $r$, the corresponding support size increases by one and the projection kills the term. When both factors are imaginary, the projections keep their cross products with $e$. Thus on the $2$ local inputs $x,y$ we need the identity
$$\sum_{e\in\mathcal B_r}(x\times e)(e\times y)=6(x\cdot y)1+3x\times y$$
in a single octonion algebra.

For $x=y$ a basis unit, the $6$ other units each give $1$. For distinct basis units $x,y$ the terms with $e=x,y$ vanish. The third point on their Fano line gives $(xe)(ey)=-xy$ by associativity on that line. For each of the $4$ points off the line we have
$$(xe)(ey)=-x(e(ey))=xy$$
since the grades of $x,e,ey$ are independent and $e(ey)=-y$. This proves the identity by bilinearity.

Taking scalar and imaginary parts, the dot product acquires the factor $-6$ and the cross product the factor $3$. Each summand of $C_\nu$ has $a$ positions of the first kind and $\nu$ of the second. We sum over the position of $e$, giving $-6a+3\nu$. These values are distinct for fixed $i,j,k$, so interpolation in the expansion of $M$ gives the formula.
\end{proof}

In the example at $d=3$ and $i=j=k=2$ we now have
$$M=-C_0+C_2,\qquad MT_{22}=6(C_0+C_2)$$
so a second measurement gives the sum of the $2$ channels whose difference we knew.

On $F_1\otimes F_1$ we can also see the effect of exchanging the $2$ inputs. Write $F$ for the flip, $E$ for the orthogonal projection onto $\bigoplus_r W_r\otimes W_r$ and $\beta=\operatorname{pr}_1m|_{F_1\otimes F_1}$. Put $\Omega_r=\sum_{e\in\mathcal B_r}e\otimes e$.

\begin{samepage}
\begin{proposition}
On $F_1\otimes F_1$ we have the $4$-leg identity
$$T_{11}-\beta^*\beta=2FE-E-K_E$$
where $K_E(x\otimes y)=(x\cdot y)\Omega_r$ for $x,y\in W_r$ and $K_E$ vanishes on $W_r\otimes W_s$ for $r\ne s$.
\end{proposition}
\end{samepage}

\begin{proof}
Both sides vanish on distinct positions. For $x\in\mathcal B_r$ we have $\beta(x\otimes x)=0$ and $T_{11}(x\otimes x)=x\otimes x-\Omega_r$ since the $6$ other units give the $6$ remaining directions with opposite signs in the $2$ factors.

For distinct $x,y\in\mathcal B_r$ let $L$ be their Fano line. Its third point contributes $y\otimes x$ to $T_{11}(x\otimes y)$. Thus
$$T_{11}(x\otimes y)=y\otimes x+\sum_{e\in\mathcal B_r-L}(xe)\otimes(ey)$$
where each pair in the sum multiplies to $xy$. Their $4$ first grades are distinct and lie off $L$. This accounts for $4$ of the $6$ ordered pairs of imaginary grades with sum equal to the grade of $xy$. The other $2$ contribute $x\otimes y-y\otimes x$ to $\beta^*(xy)$. Subtracting gives $2y\otimes x-x\otimes y$, as claimed.
\end{proof}

The program \texttt{span.py} verifies the local calculation on the $7$ imaginary units. The action of $G_2^d$ preserves multiplication. Preserving also the diagonal map $\Delta(\delta_x)=\delta_x\otimes\delta_x$ on a finite loop would force every ordinary algebra automorphism to permute the basis, by comparing coefficients of a nonzero vector $v$ with $\Delta v=v\otimes v$. A connected group acting this way therefore acts trivially.

\section{Computational checks}

The programs are available on the authors' GitHub pages. Run \texttt{python3 -B check.py} in their directory with Python 3.11, NumPy and assertions enabled. It compares independent CPU calculations with the GPU record \texttt{results.txt}. The reference output is in \texttt{verified.txt}. The script \texttt{foundation.py} checks the binary factors, radical and operator dimensions through $4$ variables modulo linear terms. The program \texttt{check\_quadratic\_pairs.py} enumerates parabolic orbits over $\mathbb F_2$ through dimension $5$ and over $\mathbb F_4$ through dimension $3$. It also compares the formula of Section 5 with the $6$ published entries and with coefficient extraction up to dimension $499$. The latter comparison checks algebraic simplification only.

For the pairs of forms in Section 4 let $r$ be the dimension of the common radical and $e=\dim M$. The GPU kernel in \texttt{forms.cu} enumerates ordered pairs of $3$-forms on $5$ binary coordinates. Each pair uses $20$ bits. Grouping by $r,e$ gives the counts
$$
\begin{array}{|rr|rr|}\hline
r&e&\text{all}&\text{independent}\\ \hline
 0&5&2604&0\\
 0&6&101556&101556\\
 0&8&312480&312480\\
 0&9&624960&624960\\
 1&5&6510&6510\\
 2&3&465&0\\
5&0&1&0\\ \hline
 &&1048576&1045506\\ \hline
\end{array}
$$
where the last column counts pairs with independent components. The $10$ rows of length $10$ have rank $e$ and their $20$ components of length $5$ have rank $5-r$. The CPU recomputes the distribution by triangular enumeration, reversing the $2$ components and eliminating at the opposite end of the row. For the separate rank-distance problem, the other kernel in \texttt{forms.cu} agrees with \texttt{distance.py} on the entire distance matrix in dimensions $3$ to $8$. The transcript records agreement on $270566472$ counts and $594$ distances. The counts refer to the indicated finite ranges.

The last total is $(2^{10}-1)(2^{10}-2)$ since these are counts in fixed coordinates, before passage to orbits or isomorphism classes of extensions.

The runner also calls \texttt{check\_operators.py}, which uses exact arithmetic in the Python 3 standard library. To run it separately use \texttt{python3 -B check\_operators.py}. The records are \texttt{check\_operators.txt} and \texttt{operators\_record.txt}.

For the cyclic group of order $3$ the program takes all $16$ normalized sign tables, all ordered pairs thereof and all $4$ normalized sign choices for $\lambda$. It compares the shift criterion with the intertwining equations along each permutation diagonal. Along such a diagonal the equations transport each coefficient by a sign from its value at the unit. The nonzero solutions can therefore be normalized to have first entry one and all entries signs. Writing $h$ for the dimension of the intertwining space, we obtain
$$\#\{h=0\}=864,\qquad \#\{h=1\}=144,\qquad \#\{h=2\}=0,\qquad \#\{h=3\}=16$$
among the $16^2\cdot4=1024$ choices of the $2$ tables and the signs.

For each normalized binary cubic the program checks the multiplication and commutator identities on every triple of grades. The counts are
$$
\begin{array}{|c|ccc|}\hline
\dim V &1&2&3\\ \hline
\text{Cubics}&2&8&128\\
\text{Commutator functions}&1&2&16\\ \hline
\end{array}
$$
where each commutator function occurs $2^{\dim V}$ times. In each fiber the program checks the diagonal phase change to a reference member using exponents modulo $4$.

It also tests both tables of order $81$, including all $531441$ Moufang triples per law, and generates both permutation groups in full. The common permutation group has order $2187$. The numbers of noncommuting ordered pairs are $0$ and $3888$. The input for these computations consists of the full tables, including the labels of the translations.

For the comparison in Section 10 run \texttt{python3 -B octonion\_pair.py} separately. The output in \texttt{octonion\_pair.txt} records the checks of the Moufang and determinant identities on all $4096$ triples for each product, the counts of $1$ and $9$ involutions, the common permutation group of order $128$ and the $64$ phase identities on the odd sector.

The separate command \texttt{python3 -B span.py} checks the operator identities in Sections 7 and 9-11 by integer arithmetic. The output is in \texttt{span.txt}. For the $2$ cubics on $U\oplus U^*$ with $\dim U=3$ it compares every graph entry under the shear of Section 7 and generates both groups of projective translations.

For the trace computation of Section 9 write $ijk$ for $x_ix_jx_k$ and $ij$ for $x_ix_j$. The program forms every product $L_xL_y$, grouping equal matrices up to sign and computing the projection by the normalized trace. Independently it polarizes the diagonal of the factor to obtain $A$ and counts each radical. The results are
$$
\begin{array}{|c|l|l|r|}\hline
n&P&\text{Eigenvalue of }D\text{ (multiplicity)}&I(A)\\ \hline
3&123&2\ (7),\ 8\ (1)&387584\\
5&123+145&2\ (16),\ 8\ (15),\ 32\ (1)&3726835712\\
6&123+456+14&4\ (49),\ 16\ (14),\ 64\ (1)&150221357056\\ \hline
\end{array}
$$
where the $2$ calculations agree on the individual entries used in the trace.

For $2$ untwisted octonion factors the program tests $B_X$ on $2$ vectors supported in one block and $2$ meeting both, with kernel dimensions $7,7,1,1$. Number the grades of a single block by their binary digits, starting at the least significant bit, and write $L_{ab}=L_{e_a}\otimes L_{e_b}$ here. For $v=(e_0\otimes e_0+\mathrm i e_1\otimes e_1)/\sqrt2$ it checks the isometry of evaluation and the value
$$\langle [L_{22}L_{14},L_{27}]v,v\rangle=-2\mathrm i$$
in the basis of Section 3 with square map $P_o$. Finally it checks the coefficients $-6,3$ on the dot and cross products and the $4$-leg identity on all $49$ ordered pairs of imaginary basis units.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}

\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{ACEB} G. Aguilar, S. Cichy, J. Eisert and L. Bittel, Full classification of Pauli Lie algebras, \href{https://arxiv.org/abs/2408.00081}{arXiv:2408.00081} (2024).

\bibitem{AM} H. Albuquerque and S. Majid, Quasialgebra structure of the octonions, \emph{J. Algebra} \textbf{220} (1999), \href{https://doi.org/10.1006/jabr.1998.7850}{188-224}.

\bibitem{Arf} C. Arf, Untersuchungen \"uber quadratische Formen in K\"orpern der Charakteristik 2. (Teil I.), \emph{J. Reine Angew. Math.} \textbf{183} (1941), \href{https://doi.org/10.1515/crll.1941.183.148}{148-167}.

\bibitem{Baer} R. Baer, Nets and groups, \emph{Trans. Amer. Math. Soc.} \textbf{46} (1939), \href{https://doi.org/10.1090/S0002-9947-1939-0000035-5}{110-141}.

\bibitem{Baez} J.C. Baez, The octonions, \emph{Bull. Amer. Math. Soc.} \textbf{39} (2002), \href{https://doi.org/10.1090/S0273-0979-01-00934-X}{145-205}.

\bibitem{Basak} T. Basak, The octonions as a twisted group algebra, \emph{Finite Fields Appl.} \textbf{50} (2018), \href{https://doi.org/10.1016/j.ffa.2017.11.003}{113-121}.

\bibitem{CG} O. Chein and E.G. Goodaire, Moufang loops with a unique nonidentity commutator (associator, square), \emph{J. Algebra} \textbf{130} (1990), \href{https://doi.org/10.1016/0021-8693(90)90087-5}{369-384}.

\bibitem{DV} D. Daly and P. Vojt\v echovsk\'y, Enumeration of nilpotent loops via cohomology, \emph{J. Algebra} \textbf{322} (2009), \href{https://doi.org/10.1016/j.jalgebra.2009.03.042}{4080-4098}.

\bibitem{DD} J. Dehaene and B. De Moor, Clifford group, stabilizer states, and linear and quadratic operations over $\mathrm{GF}(2)$, \emph{Phys. Rev. A} \textbf{68} (2003), \href{https://doi.org/10.1103/PhysRevA.68.042318}{042318}.

\bibitem{DraL} A. Dr\'apal, On multiplication groups of left conjugacy closed loops, \emph{Comment. Math. Univ. Carolin.} \textbf{45} (2004), \href{https://dml.cz/handle/10338.dmlcz/119452}{223-236}.

\bibitem{Dra} A. Dr\'apal and P. Vojt\v echovsk\'y, Moufang loops that share associator and three quarters of their multiplication tables, \emph{Rocky Mountain J. Math.} \textbf{36} (2006), \href{https://doi.org/10.1216/rmjm/1181069461}{425-455}.

\bibitem{Griess} R.L. Griess, Jr., Code loops, \emph{J. Algebra} \textbf{100} (1986), \href{https://doi.org/10.1016/0021-8693(86)90075-X}{224-234}.

\bibitem{HsuC} T. Hsu, Explicit constructions of code loops as centrally twisted products, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{128} (2000), \href{https://doi.org/10.1017/S030500419900403X}{223-232}.

\bibitem{Hsu} T. Hsu, Moufang loops of class 2 and cubic forms, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{128} (2000), \href{https://doi.org/10.1017/S0305004199003977}{197-222}.

\bibitem{Kup} G. Kuperberg, Spiders for rank 2 Lie algebras, \emph{Comm. Math. Phys.} \textbf{180} (1996), \href{https://doi.org/10.1007/BF02101184}{109-151}.

\bibitem{MO} S. Morier-Genoud and V. Ovsienko, A series of algebras generalizing the octonions and Hurwitz-Radon identity, \emph{Comm. Math. Phys.} \textbf{306} (2011), \href{https://doi.org/10.1007/s00220-011-1279-9}{83-118}.

\bibitem{Moufang} R. Moufang, Zur Struktur von Alternativk\"orpern, \emph{Math. Ann.} \textbf{110} (1935), \href{https://doi.org/10.1007/BF01448037}{416-430}.

\bibitem{NR} B. Nagy and D.M. Roberts, (Re)constructing code loops, \emph{Amer. Math. Monthly} \textbf{128} (2021), \href{https://doi.org/10.1080/00029890.2021.1852047}{151-161}.

\bibitem{nagy} G.P. Nagy and P. Vojt\v echovsk\'y, The Moufang loops of order 64 and 81, \emph{J. Symbolic Comput.} \textbf{42} (2007), \href{https://doi.org/10.1016/j.jsc.2007.06.004}{871-883}.

\bibitem{OV} E.A. O'Brien and P. Vojt\v echovsk\'y, Code loops in dimension at most 8, \emph{J. Algebra} \textbf{473} (2017), \href{https://doi.org/10.1016/j.jalgebra.2016.11.006}{607-626}.

\bibitem{Rota} G.-C. Rota, On the foundations of combinatorial theory. I. Theory of M\"obius functions, \emph{Z. Wahrscheinlichkeitstheorie Verw. Gebiete} \textbf{2} (1964), \href{https://doi.org/10.1007/BF00531932}{340-368}.

\bibitem{Smith} J.D.H. Smith, Entropy, character theory and centrality of finite quasigroups, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{108} (1990), \href{https://doi.org/10.1017/S0305004100069334}{435-443}.

\bibitem{VC} P. Vojt\v echovsk\'y, Combinatorial aspects of code loops, \emph{Comment. Math. Univ. Carolin.} \textbf{41} (2000), \href{https://dml.cz/handle/10338.dmlcz/119176}{429-435}.

\bibitem{Ward} H.N. Ward, Combinatorial polarization, \emph{Discrete Math.} \textbf{26} (1979), \href{https://doi.org/10.1016/0012-365X(79)90123-7}{185-197}.

\end{thebibliography}
\end{document}